\documentclass[10pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array}
\usepackage[margin=0.95in]{geometry}
\usepackage{enumitem}
\setlist{itemsep=1.5pt, topsep=3pt, parsep=0pt}

\usepackage{tikz}
\usetikzlibrary{shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={Bresinsky's problem (1975) has a negative answer},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\kk}{\Bbbk}
\newcommand{\edim}{\operatorname{edim}}
\newcommand{\PF}{\operatorname{PF}}
\newcommand{\Betti}{\operatorname{Betti}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\msg}{\operatorname{msg}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Mcirc}{\mathcal{M}^{\circ}}

\title[Bresinsky's problem (1975) has a negative answer]{Bresinsky's problem (1975) has a negative answer}
\author{Dave Goel}
\gdef\fnone{\raggedright Expanded version, with further results~\cite{GoelExp}: \url{https://doi.org/10.5281/zenodo.24633631}\spacefactor=3000 }
\gdef\fntwo{\raggedright The semigroup and graded Betti number results in Theorems~\ref{thm:S8}--\ref{thm:e5quad}, Corollary~\ref{cor:e5cor} (proving $t(S) \le 473$ independently), and Theorem~\ref{thm:S5_60} are proved in Lean~4 from Lean's three standard axioms alone, and checked with lake comparator using nanoda~0.4.32: \url{https://github.com/david44hello/paper_bresinsky-1975-problem/tree/v1.00/lean}\spacefactor=3000 }

\begin{document}

\maketitle\footnotetext[1]{\fnone}\footnotetext[2]{\fntwo}

\begin{center}
\footnotesize First version: November 28, 2026. This version (1.00): November 29, 2026.
\end{center}

\begin{abstract}
Fix $e \ge 2$ positive integers $n_1 < \dots < n_e$ with $\gcd(n_1, \dots, n_e) = 1$, none a nonnegative integer sum of the others; the additive monoid $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ of all nonnegative integer combinations is a \emph{numerical semigroup} of embedding dimension $\edim(S) = e$. Its minimal presentation size $\rho(S)$ is the minimum number of basic sum-relations from which all others follow---equivalently, the minimum number of binomial generators of the defining toric ideal of the monomial curve ring $\kk[S] = \kk[t^{n_1}, \dots, t^{n_e}]$. The semigroup $S$ is \emph{symmetric} if every integer $z \in \Z$ satisfies $z \in S \iff F(S) - z \notin S$, where $F(S) = \max(\Z \setminus S)$ is its largest gap (equivalently, $\kk[S]$ is Gorenstein). Setting $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\}$, Bresinsky proved in 1975 that $S(4) = 5$ even though $\rho$ is unbounded for general $4$-generated numerical semigroups, and asked whether $S(e) < \infty$ for every $e$. Every case $e \ge 5$ has remained open for fifty-one years.

We settle Bresinsky's problem in opposite directions across embedding dimensions by self-contained, computer-free proofs. For $e = 8$, we construct an explicit family of symmetric semigroups $H_8(m)$ ($m \ge 2$), with generators forming an affine image of the Boolean cube $\{0, 1\}^3$, satisfying $\rho(H_8(m)) \ge m - 1$; inductive gluing yields symmetric $e$-generated semigroups $H_e(m)$ with $\rho(H_e(m)) \ge m + e - 9 \to \infty$, proving $S(e) = \infty$ for all $e \ge 8$. Along $H_e(m)$, all interior graded Betti numbers $b_i(\kk[H_e(m)])$ ($1 \le i \le e - 2$, the interior syzygy ranks) diverge together over every field $\kk$ while the Cohen--Macaulay type $b_{e-1}$ (the number of pseudo-Frobenius numbers, i.e., gaps $x \notin S$ with $x + n_j \in S$ for each generator $n_j$) stays $1$, refuting both Stamate's (2018) problem and the Moscariello--Sammartano uniform boundedness problem in every interior homological degree for all $e \ge 8$. In contrast, for $e = 5$ an order-theoretic method on minimal relations grouped by generator support yields the quadratic bound $\rho(S) \le 5 + 75\,t(S)^2$ in terms of Cohen--Macaulay type $t(S) \ge 1$. Combined with published type bounds of Moscariello ($t(S) \le 473$ for almost-symmetric semigroups) and Moscariello--Strazzanti ($t(S) \le 40$ for non-almost-symmetric nearly Gorenstein semigroups), this gives $\rho(S) \le 16{,}779{,}680$ across both classes ($\le 120{,}005$ in the latter). Refining the same method in the symmetric case ($t(S) = 1$, where $\rho \le 80$ already follows) gives $S(5) \le 60$ unconditionally, removing Bresinsky's 1979 four-sum hypothesis $n_i + n_j = n_h + n_k$ for four distinct indices and leaving only the dimensions $e \in \{6, 7\}$ open.\footnotemark[1] These results are verified in Lean.\footnotemark[2]
\end{abstract}

\section{Introduction}

Fix an integer $e \ge 2$ and let $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ be a numerical semigroup of embedding dimension $\edim(S) = e$, meaning that $n_1 < \dots < n_e$ are positive integers with $\gcd(n_1, \dots, n_e) = 1$ and no generator is a nonnegative integer combination of the others. Two distinct nonnegative integer combinations of $n_1, \dots, n_e$ with the same sum define a relation of $S$, and the cardinality $\rho(S)$ of a minimal presentation of $S$ is the minimum number of relations from which all others follow. Algebraically, over any field $\kk$, $\rho(S)$ equals both the minimum number of binomial generators of the defining toric ideal $I_S \subset R = \kk[x_1, \dots, x_e]$ of the monomial curve ring $\kk[S] = \kk[t^{n_1}, \dots, t^{n_e}] \cong R/I_S$ and the first Betti number $b_1(\kk[S]) = \dim_\kk \Tor_1^R(\kk[S], \kk)$ (equivalently $b_1(\kk[[S]])$ for the completed local ring $\kk[[t^{n_1}, \dots, t^{n_e}]]$). More generally, the Betti numbers $b_i(\kk[S])$ count minimal $i$-th syzygies, and $b_{e-1}(\kk[S]) = t(S)$ is the Cohen--Macaulay type, i.e., the number of pseudo-Frobenius numbers (gaps $x \in \Z \setminus S$ with $x + n_j \in S$ for each generator $n_j$).

\begin{figure}[p!]
\centering
\begin{tikzpicture}[scale=0.86, transform shape, font=\footnotesize, >=stealth]

\definecolor{holdsG}{RGB}{42,157,86}
\definecolor{holdsLight}{RGB}{212,240,221}
\definecolor{partG}{RGB}{246,214,132}
\definecolor{failsR}{RGB}{201,58,52}
\definecolor{failsLight}{RGB}{249,218,216}
\definecolor{unkGrey}{gray}{0.84}
\definecolor{frameC}{gray}{0.25}

\begin{scope}[shift={(0.0, 15.45)}]
  \draw[fill=holdsG, draw=black, line width=0.5pt] (0.0, 0.0) rectangle (0.34, 0.26);
  \node[anchor=west, font=\scriptsize] at (0.42, 0.13) {\textbf{Holds / Finite}};
  \draw[fill=partG, draw=black, line width=0.5pt] (3.15, 0.0) rectangle (3.49, 0.26);
  \node[anchor=west, font=\scriptsize] at (3.57, 0.13) {\textbf{Partial} (some degrees / directions)};
  \draw[fill=failsR, draw=black, line width=0.5pt] (8.65, 0.0) rectangle (8.99, 0.26);
  \node[anchor=west, font=\scriptsize] at (9.07, 0.13) {\textbf{Fails / Ruled out}};
  \draw[fill=unkGrey, draw=black, line width=0.5pt] (12.35, 0.0) rectangle (12.69, 0.26);
  \node[anchor=west, font=\scriptsize] at (12.77, 0.13) {\textbf{Open} (unknown)};
\end{scope}

\node[anchor=west, font=\small\bfseries] at (0, 14.88) {(a) Bresinsky's Problem (1975): Is $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \operatorname{edim}(H)=e\} < \infty$?};

\def\yHdr{14.15}
\def\yBef{12.65}
\def\yAft{11.00}
\def\hRow{1.36}

\node[font=\scriptsize\bfseries] at (3.025, \yHdr+0.20) {$e = 3$};
\node[font=\scriptsize\bfseries] at (4.50, \yHdr+0.20) {$e = 4$};
\node[font=\scriptsize\bfseries] at (6.625, \yHdr+0.20) {$e = 5$};
\node[font=\scriptsize\bfseries] at (8.525, \yHdr+0.20) {$e = 6$};
\node[font=\scriptsize\bfseries] at (9.575, \yHdr+0.20) {$e = 7$};
\node[font=\scriptsize\bfseries] at (12.475, \yHdr+0.20) {All $e \ge 8\;\;(e = 8, 9, 10, \dots)$};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \yBef+0.68) {\textbf{Before}\\[-1pt]1975--2026\\[-1pt]{\tiny (51 years open)}};

\fill[holdsLight] (2.30, \yBef) rectangle (5.25, \yBef+\hRow);
\fill[unkGrey]    (5.25, \yBef) rectangle (14.85, \yBef+\hRow);

\draw[frameC, line width=0.6pt] (2.30, \yBef) rectangle (14.85, \yBef+\hRow);
\foreach \x in {3.75, 5.25, 8.00, 9.05, 10.10} {
  \draw[frameC, thin] (\x, \yBef) -- (\x, \yBef+\hRow);
}

\node[align=center, font=\scriptsize] at (3.025, \yBef+0.68) {$S(3)=2$\\[-1pt]{\tiny Herzog}\\[-2pt]{\tiny 1970}};
\node[align=center, font=\scriptsize] at (4.50, \yBef+0.68) {$S(4)=5$\\[-1pt]{\tiny Bresinsky}\\[-2pt]{\tiny 1975}};
\node[align=center, font=\scriptsize] at (6.625, \yBef+0.68) {\textbf{Open}\\[-1pt]{\tiny ($S(5) \ge 13$; $\le 13$ with}\\[-2pt]{\tiny $4$-sum, Bresinsky '79)}};
\node[align=center, font=\scriptsize] at (8.525, \yBef+0.68) {Open};
\node[align=center, font=\scriptsize] at (9.575, \yBef+0.68) {Open};
\node[align=center, font=\scriptsize] at (12.475, \yBef+0.68) {\textbf{Open for all $e \ge 8$}\\[-1pt]{\tiny (no finite bound and no}\\[-2pt]{\tiny counterexample known)}};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \yAft+0.68) {\textbf{After}\\[-1pt]\textbf{This paper}\\[-1pt]{\tiny (2026)}};

\fill[holdsLight] (2.30, \yAft) rectangle (5.25, \yAft+\hRow);
\fill[holdsG]     (5.25, \yAft) rectangle (8.00, \yAft+\hRow);
\fill[unkGrey]    (8.00, \yAft) rectangle (10.10, \yAft+\hRow);
\fill[failsR]     (10.10, \yAft) rectangle (14.85, \yAft+\hRow);

\draw[black, line width=0.8pt] (2.30, \yAft) rectangle (14.85, \yAft+\hRow);
\foreach \x in {3.75, 5.25, 8.00, 9.05, 10.10} {
  \draw[black, thin] (\x, \yAft) -- (\x, \yAft+\hRow);
}

\node[align=center, font=\scriptsize] at (3.025, \yAft+0.68) {$S(3)=2$};
\node[align=center, font=\scriptsize] at (4.50, \yAft+0.68) {$S(4)=5$};
\node[align=center, font=\scriptsize, text=white] at (6.625, \yAft+0.68) {\textbf{FINITE}\\[-1pt]$13 \le S(5) \le 60$\\[-1pt]{\tiny (Theorem~\ref*{thm:S5_60})}};
\node[align=center, font=\scriptsize] at (8.525, \yAft+0.68) {\textbf{Open}};
\node[align=center, font=\scriptsize] at (9.575, \yAft+0.68) {\textbf{Open}};
\node[align=center, font=\scriptsize, text=white] at (12.475, \yAft+0.68) {\textbf{INFINITE: $S(e) = \infty$}\\[-1pt]$\rho(H_e(m)) \ge m + e - 9 \to \infty$\\[-1pt]{\tiny (all $b_i \to \infty$, $1 \le i \le e-2$)}};

\draw[->, very thick, holdsG] (6.625, \yBef-0.04) -- (6.625, \yAft+\hRow+0.04);
\draw[->, very thick, failsR] (12.475, \yBef-0.04) -- (12.475, \yAft+\hRow+0.04);

\node[anchor=west, font=\small\bfseries] at (0, 10.22) {(b) Resolution of $S(5)$: collapsing $[13, \infty]$ (open since 1975; lower bound $13$ since 1979) to $[13, 60]$};

\def\ySbef{9.26}
\def\ySaft{8.38}
\def\hBar{0.58}

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \ySbef+0.29) {\textbf{Before}\\[-2pt]{\tiny (Bresinsky '79)}};
\fill[failsLight] (2.30, \ySbef) rectangle (4.10, \ySbef+\hBar);
\fill[unkGrey]    (4.10, \ySbef) rectangle (14.85, \ySbef+\hBar);
\draw[frameC, line width=0.6pt] (2.30, \ySbef) rectangle (14.85, \ySbef+\hBar);
\draw[black, line width=1.4pt] (4.10, \ySbef-0.07) -- (4.10, \ySbef+\hBar+0.07);
\node[font=\tiny, text=failsR!85!black] at (3.20, \ySbef+0.29) {$< 13$ ruled out};
\node[font=\scriptsize] at (9.48, \ySbef+0.29) {Unbounded range: $13 \le S(5) \le \infty$ (could be infinite)};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \ySaft+0.29) {\textbf{After}\\[-2pt]{\tiny This paper}};
\fill[failsLight] (2.30, \ySaft) rectangle (4.10, \ySaft+\hBar);
\fill[unkGrey]    (4.10, \ySaft) rectangle (8.80, \ySaft+\hBar);
\fill[failsR]     (8.80, \ySaft) rectangle (14.85, \ySaft+\hBar);
\draw[black, line width=0.8pt] (2.30, \ySaft) rectangle (14.85, \ySaft+\hBar);
\draw[black, line width=1.4pt] (4.10, \ySaft-0.07) -- (4.10, \ySaft+\hBar+0.07);
\draw[holdsG, line width=2.2pt] (8.80, \ySaft-0.09) -- (8.80, \ySaft+\hBar+0.09);
\node[font=\tiny, text=failsR!85!black] at (3.20, \ySaft+0.29) {$< 13$ ruled out};
\node[font=\scriptsize\bfseries] at (6.45, \ySaft+0.29) {Remaining range $[13, 60]$};
\node[font=\scriptsize, text=white] at (11.82, \ySaft+0.29) {\textbf{Ruled out by Theorem~\ref*{thm:S5_60}: $S(5) \le 60$}};

\draw[black, thin] (2.30, \ySaft-0.18) -- (14.85, \ySaft-0.18);
\foreach \x/\lbl in {2.30/$0$, 4.10/$13$, 8.80/$60$ {\tiny(proved cap)}, 14.85/$\infty$} {
  \draw[black, thin] (\x, \ySaft-0.12) -- (\x, \ySaft-0.24) node[below, font=\scriptsize] {\lbl};
}

\node[anchor=west, font=\small\bfseries] at (0, 7.22) {(c) Before and after on three open problems in the Moscariello--Sammartano survey (2025)};

\def\xL{3.95}
\def\xC{5.95}
\def\xD{9.15}
\def\xE{10.25}
\def\xR{14.85}

\def\hBef{0.84}
\def\hAft{0.96}
\def\gBA{0.15}
\def\gBlk{0.20}

\node[font=\scriptsize\bfseries] at (4.95, 6.78) {$e \in \{3, 4\}$};
\node[font=\scriptsize\bfseries] at (7.55, 6.78) {$e = 5$};
\node[font=\scriptsize\bfseries] at (9.70, 6.78) {$e \in \{6, 7\}$};
\node[font=\scriptsize\bfseries] at (12.55, 6.78) {All $e \ge 8$};

\def\yOneB{5.64}
\pgfmathsetmacro{\yOneA}{\yOneB-\gBA-\hAft}
\pgfmathsetmacro{\yOneMid}{(\yOneB+\hBef+\yOneA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yOneMid) {\textbf{Problem 17}\\[-1pt]Bresinsky (1975)\\[-1pt]{\tiny Symmetric $S(e) < \infty$?}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yOneB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yOneA+0.48) {After};

\fill[holdsLight] (\xL, \yOneB) rectangle (\xC, \yOneB+\hBef);
\fill[unkGrey]    (\xC, \yOneB) rectangle (\xR, \yOneB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yOneB) rectangle (\xR, \yOneB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yOneB) -- (\x, \yOneB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yOneB+0.42) {$S(3)=2$\\[1pt]$S(4)=5$};
\node[align=center, font=\tiny] at (7.55, \yOneB+0.42) {\textbf{Open}\\[1pt]($S(5)\ge 13$; $\le 13$ w/ $4$-sum)};
\node[align=center, font=\tiny] at (9.70, \yOneB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yOneB+0.42) {\textbf{Open} (no bound, no counterexample)};

\fill[holdsLight] (\xL, \yOneA) rectangle (\xC, \yOneA+\hAft);
\fill[holdsG]     (\xC, \yOneA) rectangle (\xD, \yOneA+\hAft);
\fill[unkGrey]    (\xD, \yOneA) rectangle (\xE, \yOneA+\hAft);
\fill[failsR]     (\xE, \yOneA) rectangle (\xR, \yOneA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yOneA) rectangle (\xR, \yOneA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yOneA) -- (\x, \yOneA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yOneA+0.48) {$S(3)=2$\\[-1pt]$S(4)=5$};
\node[align=center, font=\scriptsize, text=white] at (7.55, \yOneA+0.48) {\textbf{HOLDS}\\[-1pt]$13 \le S(5) \le 60$};
\node[align=center, font=\scriptsize] at (9.70, \yOneA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yOneA+0.48) {\textbf{FAILS:} $S(e) = \infty$\\[-1pt]{\tiny via $H_e(m)$ with $t(H_e(m))=1$}};

\draw[->, thick, holdsG] (7.55, \yOneB-0.02) -- (7.55, \yOneA+\hAft+0.02);
\draw[->, thick, failsR] (12.55, \yOneB-0.02) -- (12.55, \yOneA+\hAft+0.02);

\pgfmathsetmacro{\yTwoB}{\yOneA-\gBlk-\hBef}
\pgfmathsetmacro{\yTwoA}{\yTwoB-\gBA-\hAft}
\pgfmathsetmacro{\yTwoMid}{(\yTwoB+\hBef+\yTwoA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yTwoMid) {\textbf{Problem 22}\\[-1pt]Stamate (2018)\\[-1pt]{\tiny Almost-sym.\ / nearly Gor.\ $b_i$}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yTwoB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yTwoA+0.48) {After};

\fill[holdsLight] (\xL, \yTwoB) rectangle (\xC, \yTwoB+\hBef);
\fill[unkGrey]    (\xC, \yTwoB) rectangle (\xR, \yTwoB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yTwoB) rectangle (\xR, \yTwoB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yTwoB) -- (\x, \yTwoB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yTwoB+0.42) {Bounded\\[0pt]Eto '17; HW '19;\\[0pt]MS '21 + B '88};
\node[align=center, font=\tiny] at (7.55, \yTwoB+0.42) {\textbf{Open} for $\rho, b_2, b_3$\\[1pt](type bounded~\cite{M23,MS25c})};
\node[align=center, font=\tiny] at (9.70, \yTwoB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yTwoB+0.42) {\textbf{Open} for all $e \ge 8$ and all $i$};

\fill[holdsLight] (\xL, \yTwoA) rectangle (\xC, \yTwoA+\hAft);
\fill[partG]      (\xC, \yTwoA) rectangle (\xD, \yTwoA+\hAft);
\fill[unkGrey]    (\xD, \yTwoA) rectangle (\xE, \yTwoA+\hAft);
\fill[failsR]     (\xE, \yTwoA) rectangle (\xR, \yTwoA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yTwoA) rectangle (\xR, \yTwoA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yTwoA) -- (\x, \yTwoA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yTwoA+0.48) {Bounded};
\node[align=center, font=\scriptsize, text=black] at (7.55, \yTwoA+0.48) {\textbf{PARTIAL} {\tiny(both classes)}\\[0pt]$\rho \le 16{,}779{,}680$ ($i=1$)\\[0pt]{\tiny (middle degrees $b_2, b_3$ open)}};
\node[align=center, font=\scriptsize] at (9.70, \yTwoA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yTwoA+0.48) {\textbf{FAILS for ALL $1 \le i \le e-2$}\\[-1pt]$b_i(\Bbbk[H_e(m)]) \ge m - 3 \to \infty$};

\draw[->, thick, partG!65!black] (7.55, \yTwoB-0.02) -- (7.55, \yTwoA+\hAft+0.02);
\draw[->, thick, failsR]         (12.55, \yTwoB-0.02) -- (12.55, \yTwoA+\hAft+0.02);

\pgfmathsetmacro{\yThreeB}{\yTwoA-\gBlk-\hBef}
\pgfmathsetmacro{\yThreeA}{\yThreeB-\gBA-\hAft}
\pgfmathsetmacro{\yThreeMid}{(\yThreeB+\hBef+\yThreeA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yThreeMid) {\textbf{Problem 24}\\[-1pt]Uniform Boundedness\\[-1pt]{\tiny All $B_i(\mathcal{F})$ finite or all $\infty$?}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yThreeB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yThreeA+0.48) {After};

\fill[holdsLight] (\xL, \yThreeB) rectangle (\xC, \yThreeB+\hBef);
\fill[unkGrey]    (\xC, \yThreeB) rectangle (\xR, \yThreeB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yThreeB) rectangle (\xR, \yThreeB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yThreeB) -- (\x, \yThreeB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yThreeB+0.42) {Holds\\[0pt]Bresinsky 1988;\\[0pt]Chomicz 2026};
\node[align=center, font=\tiny] at (7.55, \yThreeB+0.42) {\textbf{Open}\\[1pt](no $t \Rightarrow \rho$ bound)};
\node[align=center, font=\tiny] at (9.70, \yThreeB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yThreeB+0.42) {\textbf{Open} for all $e \ge 8$};

\fill[holdsLight] (\xL, \yThreeA) rectangle (\xC, \yThreeA+\hAft);
\fill[partG]      (\xC, \yThreeA) rectangle (\xD, \yThreeA+\hAft);
\fill[unkGrey]    (\xD, \yThreeA) rectangle (\xE, \yThreeA+\hAft);
\fill[failsR]     (\xE, \yThreeA) rectangle (\xR, \yThreeA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yThreeA) rectangle (\xR, \yThreeA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yThreeA) -- (\x, \yThreeA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yThreeA+0.48) {Holds};
\node[align=center, font=\scriptsize, text=black] at (7.55, \yThreeA+0.48) {\textbf{PARTIAL} ($t \Rightarrow \rho$)\\[0pt]$\rho(S) \le 5 + 75\,t^2$\\[0pt]{\tiny ($b_2, b_3$ \& $\rho \Rightarrow t$ open)}};
\node[align=center, font=\scriptsize] at (9.70, \yThreeA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yThreeA+0.48) {\textbf{FAILS for ALL $1 \le i \le e-2$}\\[-1pt]$B_{e-1}=1 < \infty$, each interior $B_i = \infty$};

\draw[->, thick, partG!65!black] (7.55, \yThreeB-0.02) -- (7.55, \yThreeA+\hAft+0.02);
\draw[->, thick, failsR]         (12.55, \yThreeB-0.02) -- (12.55, \yThreeA+\hAft+0.02);

\end{tikzpicture}
\caption{Landscape of Bresinsky's problem (1975) and its companion questions before and after this paper. Dark green marks new full positive finiteness results, light green marks previously known positive results, amber marks partial progress (specific degrees or one-way implications), red marks disproofs or ruled-out regions, and grey marks open cases. \textbf{(a)}~Before this paper, $S(e)$ was known only for $e \le 4$, leaving all $e \ge 5$ open for 51 years. We prove $S(5) \le 60$ (Theorem~\ref{thm:S5_60}) and $S(e) = \infty$ for every $e \ge 8$ (Theorem~\ref{thm:S8}), leaving only $e \in \{6, 7\}$ open. \textbf{(b)}~The unbounded range $[13, \infty]$ for $S(5)$ (open since 1975, with lower bound $13$ since 1979) collapses to $[13, 60]$: values below $13$ are ruled out by Bresinsky's 1979 examples (light red) and values above $60$ are ruled out by Theorem~\ref{thm:S5_60} (dark red, green boundary bar at $60$). \textbf{(c)}~Before-and-after impact on Problems~17, 22 (Betti bounds for almost-symmetric and nearly Gorenstein semigroups), and 24 (whether the Betti suprema $B_i(\mathcal{F})$ of a fixed-$e$ family $\mathcal{F}$ are all finite or all infinite) of the Moscariello--Sammartano survey~\cite{MS25b}: all three were open across $e \ge 5$ (except the type bounds $t \le 473$~\cite{M23} and $t \le 40$~\cite{MS25c} for Problem~22 at $e=5$); this paper proves full or partial positive bounds at $e=5$ (bounding $\rho$ across both Problem~22 classes, leaving only $b_2, b_3$ open), disproves Problem~17 for all $e \ge 8$, and disproves Problems~22 and~24 in every interior degree $1 \le i \le e-2$ for all $e \ge 8$.}
\label{fig:survey}
\end{figure}

How large can $\rho(S)$ be when the embedding dimension $e$ is fixed? For $e = 3$, Herzog~\cite{H70} proved that $\rho(S) \in \{2, 3\}$, with $\rho(S) = 2$ precisely when $S$ is symmetric. At $e = 4$, Henrik Bresinsky~\cite{B75a,B75b} discovered a striking dichotomy in 1975. For arbitrary $4$-generated numerical semigroups, $\rho(S)$ can be arbitrarily large~\cite{B75b}. Yet if $S$ is \emph{symmetric}---meaning that its largest gap (Frobenius number) $F(S) = \max(\Z \setminus S)$ satisfies $z \in S \iff F(S) - z \notin S$ for all $z \in \Z$, which by Kunz's theorem~\cite{K70} holds precisely when $\kk[S]$ is Gorenstein---then $\rho(S) \in \{3, 5\}$~\cite{B75a}. Defining
\[
S(e) := \sup\bigl\{\rho(H) : H \text{ is a symmetric numerical semigroup with } \edim(H) = e\bigr\},
\]
we thus have $S(3) = 2$ and $S(4) = 5$.

\emph{Bresinsky's problem}~\cite{B75a} asks whether $S(e) < \infty$ for every integer $e \ge 2$. Despite fifty-one years of research, every dimension $e \ge 5$ remained open; in their standard open-problems survey~\cite[Section~4, Problem~17]{MS25b}, Moscariello and Sammartano describe it as ``arguably the oldest open problem in the theory of numerical semigroups.'' Part of its difficulty is that Gorenstein symmetry alone cannot force a bound: by the Buchsbaum--Eisenbud structure theorem~\cite{BE77}, general codimension-$3$ Gorenstein rings admit Betti vectors $(1, 2k+1, 2k+1, 1)$ for arbitrarily large $k$, so any bound on $S(e)$ must exploit the additive arithmetic of numerical semigroups rather than homological algebra alone.

Over the past half-century, partial progress appeared only under extra algebraic hypotheses or in $e = 4$:
\begin{itemize}
\item For a symmetric $e = 5$ semigroup $H$ satisfying the special four-sum condition $n_i + n_j = n_h + n_k$ for four distinct indices, Bresinsky~\cite{B79} proved $\rho(H) \le 13$ and exhibited examples achieving equality, giving $S(5) \ge 13$.
\item For arbitrary $e = 4$ semigroups of Cohen--Macaulay type $t(S)$, Bresinsky~\cite{B88} proved $\rho(S) \le 4 + 9\,t(S)$; very recently, Chomicz~\cite{C26} sharpened this to $t(S) - 11 \le \rho(S) \le 4\,t(S) + 5$, settling Moscariello and Sammartano's Problem~25 and establishing uniform boundedness of all Betti numbers at $e = 4$.
\item For almost-symmetric numerical semigroups (defined in Section~\ref{sec:prelim}) at $e = 4$, Eto~\cite{E17} and Herzog--Watanabe~\cite{HW19} proved $\rho(S) \le 7$ (bounding all Betti numbers alongside $t(S) \le 3$); for nearly Gorenstein semigroups at $e = 4$, Moscariello--Strazzanti~\cite{MS21} proved $t(S) \le 3$, which combined with Bresinsky's bound~\cite{B88} yields bounded Betti numbers at $e = 4$. At $e = 5$, Moscariello~\cite{M23} proved $t(S) \le 473$ for almost-symmetric semigroups and Moscariello--Strazzanti~\cite[Theorem~2.10]{MS25c} proved $t(S) \le 40$ for non-almost-symmetric nearly Gorenstein semigroups (bounding $t(S) \le 473$ across both classes). This left boundedness of $\rho(S)$, $b_2$, and $b_3$ open for both classes at $e = 5$ and all Betti numbers open for both classes at $e \ge 6$ (Stamate's problem~\cite[Question~3.7]{S18}, listed as Problem~22 in~\cite{MS25b}).
\end{itemize}
More broadly, Moscariello and Sammartano~\cite[Section~6, Problem~24]{MS25b} asked whether for every family $\mathcal{F}$ of numerical semigroups of fixed embedding dimension $e$, the suprema $B_i(\mathcal{F}) := \sup\{b_i(\kk[S]) : S \in \mathcal{F}\}$ ($1 \le i \le e - 1$) are either all finite or all infinite.

In this paper we resolve Bresinsky's problem in opposite directions across embedding dimensions---positively at $e = 5$ and negatively for all $e \ge 8$---and simultaneously refute Problems~22 and~24 in every interior homological degree for all $e \ge 8$. Figure~\ref{fig:survey} and Table~\ref{tab:summary} summarize the landscape before and after our results.

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{4.05cm}>{\raggedright\arraybackslash}p{4.95cm}l@{}}
\toprule
\textbf{Problem / Regime} & \textbf{Best Known Before} & \textbf{This Paper} & \textbf{Status} \\
\midrule
Bresinsky $S(e)$, $e \in \{3, 4\}$ & $S(3) = 2$~\cite{H70},\; $S(4) = 5$~\cite{B75a} & --- & Known \\
Bresinsky $S(5)$ (Prob.~17) & Open ($S(5) \ge 13$; $\le 13$ with $4$-sum only~\cite{B79}) & $S(5) \le 60$ (so $13 \le S(5) \le 60$) & \textbf{HOLDS} \\
Bresinsky $S(e)$, $e \ge 8$ (Prob.~17) & Open for all $e \ge 8$ & $S(e) = \infty$ ($\rho(H_e(m)) \ge m+e-9$) & \textbf{FAILS} \\
Uniform bdd.\ $e = 5$ (Prob.~24, $t \Rightarrow \rho$) & No bound known & $\rho(S) \le 5 + 75\,t^2$ (all $t \ge 1$) & \textbf{PARTIAL} ($t \Rightarrow \rho$) \\
Almost-sym.\ / n.\ Gor.\ $e = 5$ (Prob.~22) & $t \le 473$~\cite{M23} ($\le 40$ non-a.-s.~\cite{MS25c}); $\rho$ open & $\rho(S) \le 16{,}779{,}680$ ($\le 120{,}005$ non-a.-s., $i=1$, Thm.~\ref{thm:e5quad} +~\cite{M23,MS25c}) & \textbf{PARTIAL} ($i=1$) \\
Almost-sym.\ / n.\ Gor.\ $e \ge 8$ (Prob.~22) & Open for all $e \ge 8$, all $i$ & $b_i(\kk[H_e(m)]) \ge m-3 \to \infty$ ($\forall\, 1 \le i \le e-2$) & \textbf{FAILS} ($1 \le i \le e-2$) \\
Uniform bdd.\ $e \ge 8$ (Prob.~24) & Open for all $e \ge 8$ & $B_{e-1}=1 < \infty$, every $B_i = \infty$ ($1 \le i \le e-2$) & \textbf{FAILS} \\
Bresinsky $S(e)$, $e \in \{6, 7\}$ & Open & Remaining open dimensions & Open \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Comparison of prior results and the theorems proved in this paper across embedding dimensions $e$ and Problems~17, 22, and 24 of~\cite{MS25b}. Theorems~\ref{thm:S8}, \ref{thm:allbetti}, \ref{thm:e5quad}, and~\ref{thm:S5_60} are self-contained and computer-free; Row~5 combines Theorem~\ref{thm:e5quad} with Moscariello's $t(S) \le 473$~\cite[Remark~17]{M23} and Moscariello--Strazzanti's $t(S) \le 40$~\cite[Theorem~2.10]{MS25c}. In Row~6, type boundedness ($i = e - 1$) remains open.}
\label{tab:summary}
\end{table}

\subsection*{Main results}

Our first theorem refutes Bresinsky's problem for all embedding dimensions $e \ge 8$ via an explicit $8$-generated Boolean-cube construction lifted by gluing.

\begin{theorem}[Negative resolution of Bresinsky's problem for all $e \ge 8$]\label{thm:S8}
For every integer $m \ge 2$, let $a_m := m(m+1)(2m+3)$ and $D_m := 2(m+1)^2$. Define the $8$-generated submonoid $H_8(m) \subseteq \N$ whose generators form an affine image of the three-dimensional Boolean cube $\{0, 1\}^3$:
\[
H_8(m) := \Bigl\langle a_m + \epsilon_1 m + \epsilon_2(m+1) + \epsilon_3 D_m \;\Big|\; (\epsilon_1, \epsilon_2, \epsilon_3) \in \{0, 1\}^3 \Bigr\rangle.
\]
Then for every $m \ge 2$:
\begin{enumerate}
\item $H_8(m)$ is a numerical semigroup of exact embedding dimension $\edim(H_8(m)) = 8$;
\item $H_8(m)$ is symmetric ($t(H_8(m)) = 1$) with Frobenius number
\[
F(H_8(m)) = 4m^4 + 12m^3 + 11m^2 + m - 1;
\]
\item its minimal presentation cardinality satisfies $\rho(H_8(m)) \ge m - 1$.
\end{enumerate}
Moreover, inductively defining $H_{e+1}(m) := 2 H_e(m) + \N d_e(m)$ for $e \ge 8$ with $d_8(m) := 2a_m + 2m + 1$ and $d_{e+1}(m) := 2 \min(H_e(m) \setminus \{0\}) + d_e(m)$ produces for every $e \ge 8$ a family $\{H_e(m)\}_{m \ge 2}$ of symmetric numerical semigroups with $\edim(H_e(m)) = e$ and $\rho(H_e(m)) = \rho(H_8(m)) + (e - 8) \ge m + e - 9$. In particular, $S(e) = \infty$ for every $e \ge 8$.
\end{theorem}

The same family $H_e(m)$ exhibits simultaneous divergence of \emph{every} interior Betti number over every field $\kk$, settling both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 in every homological degree $1 \le i \le e - 2$ for all $e \ge 8$.

\begin{theorem}[Simultaneous divergence of all interior Betti numbers for $e \ge 8$]\label{thm:allbetti}
Let $\kk$ be an arbitrary field, and let $H_e(m)$ ($e \ge 8$, $m \ge 2$) be the symmetric family of Theorem~\ref{thm:S8}. Then:
\begin{enumerate}
\item For $H_8(m)$, the Betti numbers satisfy $b_0 = b_7 = 1$, $b_i = b_{7-i}$ for $0 \le i \le 7$, with $b_1(\kk[H_8(m)]) \ge m - 1$, $b_2(\kk[H_8(m)]) \ge m - 2$, and $b_3(\kk[H_8(m)]) \ge m - 3$.
\item For every $e \ge 8$ and $0 \le i \le e - 1$,
\[
b_i(\kk[H_e(m)]) = \sum_{j=0}^{e-8} \binom{e-8}{j}\, b_{i-j}(\kk[H_8(m)])
\]
(with $b_k := 0$ outside $[0, 7]$). Consequently, for every $e \ge 8$ and every interior homological degree $1 \le i \le e - 2$,
\[
b_i(\kk[H_e(m)]) \ge m - 3 \xrightarrow{\;m \to \infty\;} \infty,
\]
while $b_0(\kk[H_e(m)]) = b_{e-1}(\kk[H_e(m)]) = 1$.
\end{enumerate}
In particular, for every $e \ge 8$, both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 have negative answers in every interior homological degree $1 \le i \le e - 2$.
\end{theorem}

In sharp contrast to $e \ge 8$, our next two theorems establish affirmative finiteness in the first open dimension $e = 5$, not merely for symmetric semigroups but for \emph{all} $5$-generated numerical semigroups of bounded Cohen--Macaulay type.

\begin{theorem}[Quadratic type-to-presentation bound in embedding dimension $5$]\label{thm:e5quad}
For every numerical semigroup $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ of embedding dimension $5$ and Cohen--Macaulay type $t = t(S) \ge 1$,
\[
\rho(S) \le 5 + 75\, t^2.
\]
\end{theorem}

Theorem~\ref{thm:e5quad} immediately yields two consequences in embedding dimension $5$:
\begin{corollary}\label{cor:e5cor}
Let $S$ be a numerical semigroup of embedding dimension $5$.
\begin{enumerate}
\item \emph{(Almost-symmetric $e = 5$, Problem~22 for $i = 1$.)} If $S$ is almost symmetric, then $\rho(S) \le 5 + 75 \cdot 473^2 = 16{,}779{,}680$.
\item \emph{(Uniform boundedness $t \Rightarrow \rho$ at $e = 5$, Problem~24.)} For any family $\mathcal{F}$ of $5$-generated numerical semigroups, $\sup_{S \in \mathcal{F}} t(S) < \infty$ implies $\sup_{S \in \mathcal{F}} \rho(S) < \infty$.
\end{enumerate}
\end{corollary}

Combining Theorem~\ref{thm:e5quad} with the published bound $t(S) \le 40$ of Moscariello and Strazzanti~\cite[Theorem~2.10]{MS25c} for non-almost-symmetric nearly Gorenstein $5$-generated semigroups likewise gives $\rho(S) \le 5 + 75 \cdot 40^2 = 120{,}005$ in that subclass (hence $\rho(S) \le 16{,}779{,}680$ across all nearly Gorenstein $5$-generated semigroups, settling Problem~22 for $i = 1$ in both classes at $e = 5$). At $t = 1$, Theorem~\ref{thm:e5quad} already gives $S(5) \le 80$ unconditionally. Refining the same order-theoretic framework yields an improved symmetric bound.

\begin{theorem}[Computer-free symmetric bound $S(5) \le 60$]\label{thm:S5_60}
Every symmetric numerical semigroup $H$ of embedding dimension $5$ satisfies
\[
\rho(H) \le 60.
\]
Consequently, over any field $\kk$, every Gorenstein monomial curve ring $\kk[H]$ of embedding dimension $5$ has Betti numbers $(1, \rho(H), 2\rho(H) - 2, \rho(H), 1)$ satisfying $b_1 = b_3 \le 60$ and $b_2 \le 118$.
\end{theorem}

\begin{remark}
In the expanded version~\cite{GoelExp}, we determine the complete minimal presentation of $H_8(m)$ and $H_e(m)$, proving $\rho(H_8(m)) = 10m + 9$ and $\rho(H_e(m)) = 10m + e + 1$ for all $e \ge 8$ and $m \ge 2$ (\cite[Section~7]{GoelExp}), and we combine the local partition bounds of Section~\ref{sec:S5_60} with two computer-certified global partition-count exclusions to sharpen the symmetric $e = 5$ upper bound further to $S(5) \le 41$ (\cite[Section~8]{GoelExp}). Every proof of Theorems~\ref{thm:S8}, \ref{thm:allbetti}, \ref{thm:e5quad}, and~\ref{thm:S5_60} in the present focused version is self-contained and computer-free; Corollary~\ref{cor:e5cor}(1) imports Moscariello's bound $t(S) \le 473$ from~\cite[Remark~17]{M23}.
\end{remark}

\subsection*{Organization and proof ideas}
Section~\ref{sec:prelim} recalls the standard facts on Betti graphs, divisor complexes, symmetry, and gluing. Section~\ref{sec:S8} proves Theorem~\ref{thm:S8}: symmetry of $H_8(m)$ is established in one shot by pairing every residue class modulo the smallest generator $a_m$ to $F + a_m$ via two explicit representation regimes, while $\rho(H_8(m)) \ge m - 1$ follows directly from Euclidean division modulo $D_m$. Section~\ref{sec:allbetti} proves Theorem~\ref{thm:allbetti} by computing the exact fibers of two explicit families of degrees in $H_8(m)$ whose divisor complexes decompose into two contractible cones intersecting in $S^0$ and the $4$-cycle $C_4$, respectively. Section~\ref{sec:e5quad} develops a mixed-union absorption method combining $(2, 2)$ and $(2, 3)$ Betti elements and proves Theorem~\ref{thm:e5quad} and Corollary~\ref{cor:e5cor} via an explicit $10$-element cyclic matching of support partitions. Section~\ref{sec:S5_60} sharpens the same mixed-union and both-sides order inequalities to prove Theorem~\ref{thm:S5_60}. Section~\ref{sec:discussion} discusses the resulting picture and the remaining open dimensions $e \in \{6, 7\}$.

\section{Preliminaries}\label{sec:prelim}

We collect standard definitions and facts from~\cite{RGS09,MS25b}. Let $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ be a numerical semigroup with minimal generating set $\msg(S) = \{n_1, \dots, n_e\}$ ($n_1 < \dots < n_e$, $\gcd(n_1, \dots, n_e) = 1$, and $e = \edim(S) \ge 2$). Since $S \ne \N$, its Frobenius number $F(S) := \max(\Z \setminus S)$ is positive. The set of \emph{pseudo-Frobenius numbers} of $S$ is
\[
\PF(S) := \{x \in \Z \setminus S : x + s \in S \text{ for all } s \in S \setminus \{0\}\},
\]
and the \emph{Cohen--Macaulay type} of $S$ is $t(S) := |\PF(S)| \ge 1$. For every $x \in \Z \setminus S$, taking $s \in S$ maximal with $x + s \notin S$ produces $f := x + s \in \PF(S)$ with $f - x = s \in S$. A numerical semigroup $S$ is \emph{symmetric} if $z \in S \iff F(S) - z \notin S$ for every $z \in \Z$, which is equivalent to $\PF(S) = \{F(S)\}$ (i.e., $t(S) = 1$) and, by Kunz's theorem~\cite{K70}, to $\kk[S]$ (equivalently $\kk[[S]]$) being Gorenstein. Two standard generalizations appear in Problem~22: $S$ is \emph{almost symmetric} if every $z \in \Z \setminus S$ satisfies either $F(S) - z \in S$ or both $z$ and $F(S) - z$ lie in $\PF(S)$, and $S$ is \emph{nearly Gorenstein} if the trace ideal of the canonical module of $\kk[S]$ contains the homogeneous maximal ideal of $\kk[S]$~\cite{MS21,MS25b}; every symmetric numerical semigroup is both almost symmetric and nearly Gorenstein.

For $h \in S \setminus \{0\}$, let $Z(h) := \{x \in \N^e : \sum_{i=1}^e x_i n_i = h\}$ be the set of factorizations of $h$, and for $x \in Z(h)$ write $\supp(x) := \{i \in \{1, \dots, e\} : x_i > 0\}$. We use three combinatorial objects attached to $h \in S \setminus \{0\}$ (with $\Delta_0 := \{\emptyset\}$):
\begin{itemize}
\item The \emph{factorization graph} $\nabla_h$ has vertex set $Z(h)$, with an edge between $x, y \in Z(h)$ whenever $\supp(x) \cap \supp(y) \ne \emptyset$.
\item The \emph{Rosales} (or \emph{generator}) \emph{graph} $G_h$ has vertex set $V_h := \{i \in \{1, \dots, e\} : h - n_i \in S\}$, with an edge $i \sim j$ whenever $h - n_i - n_j \in S$.
\item The \emph{squarefree divisor complex} is the abstract simplicial complex
\[
\Delta_h := \Bigl\{ I \subseteq \{1, \dots, e\} : h - \sum_{i \in I} n_i \in S \Bigr\}
\]
(which contains $\emptyset$ since $h \in S$).
\end{itemize}
For every $h \in S \setminus \{0\}$, every $x \in Z(h)$ has nonempty support forming a clique in $G_h$, and every vertex or edge of $G_h$ extends to a factorization in $Z(h)$. Thus $\nabla_h$, $G_h$, and the $1$-skeleton of $\Delta_h$ have canonically bijective connected components; write $c(h)$ for their common number of connected components. By Rosales's theorem~\cite{R96} (see~\cite[Chapter~8]{RGS09}), $h \in S \setminus \{0\}$ is a \emph{Betti element} ($h \in \Betti(S)$) if and only if $c(h) \ge 2$, and the cardinality of every minimal presentation of $S$ is
\begin{equation}\label{eq:rosales}
\rho(S) = \sum_{h \in \Betti(S)} \bigl(c(h) - 1\bigr).
\end{equation}
More generally, over any field $\kk$, let $R = \kk[x_1, \dots, x_e]$ with $S$-grading $\deg(x_i) = n_i$, and let $\beta_{i, h}(\kk[S]) := \dim_\kk \Tor_i^R(\kk[S], \kk)_h$ and $b_i(\kk[S]) := \sum_{h \in S} \beta_{i, h}(\kk[S])$ ($0 \le i \le e - 1$). By the Campillo--Marijuán and Bruns--Herzog formula~\cite{CM91,BH97}, for every $h \in S$ and every $i \ge 1$,
\begin{equation}\label{eq:cmbh}
\beta_{i, h}(\kk[S]) = \dim_\kk \widetilde{H}_{i-1}(\Delta_h; \kk),
\end{equation}
where $\widetilde{H}_{i-1}$ denotes reduced simplicial homology over $\kk$. In particular, $b_1(\kk[S]) = \rho(S)$ and $b_{e-1}(\kk[S]) = t(S)$; by flatness of completion, $b_i(\kk[S]) = b_i(\kk[[S]])$. When $H$ is symmetric, $\kk[H]$ is a $1$-dimensional Gorenstein domain of codimension $e - 1$, so its minimal graded free $R$-resolution is self-dual, giving $b_i(\kk[H]) = b_{e-1-i}(\kk[H])$ for $0 \le i \le e - 1$.

Finally, if $H$ is a numerical semigroup and $d \in H \setminus (\{0\} \cup \msg(H))$ is odd, then $H' := 2H + \N d$ is a \emph{gluing} of $H$ and $\N$~\cite{D76,R97}. By~\cite[Chapters~8--9]{RGS09} and~\cite{D76,R97}, $H'$ is symmetric whenever $H$ is symmetric, $\rho(H') = \rho(H) + 1$, and the defining ideal of $\kk[H']$ in $R' = R[z]$ is $I_{H'} = I_H R' + (z^2 - M)$, where $M \in R$ is any monomial of degree $d$ in $H$.

\section{Negative Resolution of Bresinsky's Problem for All $e \ge 8$}\label{sec:S8}

Fix an integer $m \ge 2$, and set
\[
A_m := (m+1)(2m+3) = 2m^2 + 5m + 3, \qquad a_m := m A_m, \qquad D_m := 2(m+1)^2 = A_m - (m+1).
\]
Notice the fundamental identity $a_m = m D_m + m(m+1)$. Let $W_m := \{0, m, m+1, 2m+1\}$. Indexing the eight vertices of $\{0, 1\}^3$ by $i = \epsilon_1 + 2\epsilon_2 + 4\epsilon_3 \in \{0, \dots, 7\}$, the generators of $H_8(m)$ are
\begin{align*}
g_0 &= a_m, & g_1 &= a_m + m, & g_2 &= a_m + m + 1, & g_3 &= a_m + 2m + 1,\\
g_4 &= a_m + D_m, & g_5 &= a_m + D_m + m, & g_6 &= a_m + D_m + m + 1, & g_7 &= a_m + D_m + 2m + 1.
\end{align*}
Since $D_m = 2m^2 + 4m + 2 > 2m + 1$, we have $g_0 < g_1 < \dots < g_7$. Figure~\ref{fig:cube} illustrates this affine Boolean cube of generators and the disjoint supports of the Betti witnesses $b_k(m)$ constructed in Subsection~\ref{subsec:S8_rho}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.88, >=stealth, font=\footnotesize]

\definecolor{layer0}{RGB}{32,110,168}
\definecolor{layer1}{RGB}{198,82,36}
\definecolor{suppA}{RGB}{201,58,52}
\definecolor{suppB}{RGB}{42,157,86}

\coordinate (g0) at (0, 0);
\coordinate (g1) at (3.6, 0);
\coordinate (g2) at (1.65, 1.25);
\coordinate (g3) at (5.25, 1.25);
\coordinate (g4) at (0, 2.95);
\coordinate (g5) at (3.6, 2.95);
\coordinate (g6) at (1.65, 4.20);
\coordinate (g7) at (5.25, 4.20);

\fill[layer0!10] (g0) -- (g1) -- (g3) -- (g2) -- cycle;
\fill[layer1!10] (g4) -- (g5) -- (g7) -- (g6) -- cycle;

\draw[gray!75, dashed, thick] (g0) -- (g2) -- (g3);
\draw[gray!75, dashed, thick] (g2) -- (g6);

\draw[suppA, line width=2.4pt] (g1) -- (g5);
\fill[suppB!18] (g0) -- (g2) -- (g6) -- cycle;
\draw[suppB, line width=2.0pt] (g0) -- (g2) -- (g6);
\draw[suppB, line width=1.2pt, densely dotted] (g0) -- (g6);

\draw[layer0, thick] (g0) -- (g1) -- (g3);
\draw[layer1, thick] (g4) -- (g5) -- (g7) -- (g6) -- cycle;
\draw[black!70, thick] (g0) -- (g4);
\draw[black!70, thick] (g3) -- (g7);

\draw[->, black!70, thick] (-1.00, 0.20) -- (-1.00, 2.75) node[midway, left=4pt, align=right, font=\scriptsize] {$+D_m$\\[1pt]{\tiny $=2(m+1)^2$}};
\draw[->, black!70, thick] (0.20, -0.72) -- (3.40, -0.72) node[midway, below, font=\scriptsize] {$+m$ ($\epsilon_1$)};
\draw[->, black!70, thick] (4.30, -0.22) -- (5.65, 0.72) node[midway, below right, font=\scriptsize] {$+(m+1)$ ($\epsilon_2$)};

\node[layer1, font=\scriptsize\bfseries, anchor=west] at (6.65, 3.60) {Layer 1 ($\epsilon_3=1$): $a_m + D_m + W_m$};
\node[layer0, font=\scriptsize\bfseries, anchor=west] at (6.65, 1.95) {Layer 0 ($\epsilon_3=0$): $a_m + W_m$};
\node[font=\scriptsize, anchor=west, text=black!80] at (6.65, 2.78) {$W_m = \{0,\, m,\, m+1,\, 2m+1\}$};

\filldraw[fill=suppB, draw=black, thick] (g0) circle (2.8pt);
\node[below left=2pt, font=\scriptsize] at (g0) {$g_0 = a_m$};

\filldraw[fill=suppA, draw=black, thick] (g1) circle (2.8pt);
\node[below=3pt, font=\scriptsize] at (g1) {$g_1 = a_m+m$};

\filldraw[fill=suppB, draw=black, thick] (g2) circle (2.8pt);
\node[right=4pt, yshift=4pt, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1pt] at (g2) {$g_2 = a_m+m+1$};

\filldraw[fill=layer0, draw=black, thick] (g3) circle (2.8pt);
\node[right=3pt, font=\scriptsize] at (g3) {$g_3 = a_m+2m+1$};

\filldraw[fill=layer1, draw=black, thick] (g4) circle (2.8pt);
\node[left=3pt, font=\scriptsize] at (g4) {$g_4 = a_m+D_m$};

\filldraw[fill=suppA, draw=black, thick] (g5) circle (2.8pt);
\node[below right=2pt, xshift=0pt, yshift=-3pt, font=\scriptsize, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt] at (g5) {$g_5 = a_m+D_m+m$};

\filldraw[fill=suppB, draw=black, thick] (g6) circle (2.8pt);
\node[above left=2pt, font=\scriptsize] at (g6) {$g_6 = a_m+D_m+m+1$};

\filldraw[fill=layer1, draw=black, thick] (g7) circle (2.8pt);
\node[above right=2pt, font=\scriptsize] at (g7) {$g_7 = a_m+D_m+2m+1$};

\begin{scope}[shift={(-1.45, -2.95)}]
  \draw[rounded corners=3pt, fill=gray!5, draw=gray!50] (0, 0) rectangle (13.30, 1.72);
  \node[anchor=north west, font=\scriptsize\bfseries] at (0.25, 1.60) {Disjoint factorizations of $b_k(m) = (m+1)a_m + k D_m + m(m+1)$ ($1 \le k \le m-1$):};
  \draw[suppA, line width=2.2pt] (0.30, 0.94) -- (0.95, 0.94);
  \node[anchor=west, font=\scriptsize] at (1.10, 0.94) {$(m+1-k)g_1 + k g_5$ \qquad\quad (support contained in the red edge $\{g_1, g_5\}$)};
  \draw[suppB, line width=2.2pt] (0.30, 0.38) -- (0.95, 0.38);
  \node[anchor=west, font=\scriptsize] at (1.10, 0.38) {$g_0 + (m-k)g_2 + k g_6$ \qquad\; (support contained in the green face $\{g_0, g_2, g_4, g_6\}$)};
\end{scope}

\end{tikzpicture}
\caption{The three-dimensional affine Boolean cube $\{0,1\}^3$ of minimal generators of $H_8(m)$ ($a_m = m(m+1)(2m+3)$, $D_m = 2(m+1)^2$). Because $(m+1)(2m+1) < D_m$, base-$D_m$ Euclidean division locks the Layer-1 multiplicity $L_1 = k$ for every factorization of $b_k(m)$ ($1 \le k \le m-1$), separating its Rosales graph into at least two disjoint faces (red vertical edge $\{g_1, g_5\}$ versus green face $\{g_0, g_2, g_4, g_6\}$).}
\label{fig:cube}
\end{figure}

\subsection{Coprimality and exact embedding dimension}
Since $g_2 - g_1 = 1$, we have $\gcd(H_8(m)) = 1$. Moreover, for all $m \ge 2$,
\[
2g_0 - g_7 = a_m - D_m - (2m+1) = 2m^3 + 3m(m - 1) - 3 \ge 16 + 6 - 3 > 0.
\]
Hence $g_7 < 2g_0$, so no generator can be expressed as a sum of two or more generators. Thus $\msg(H_8(m)) = \{g_0, \dots, g_7\}$ and $\edim(H_8(m)) = 8$, proving part~(1) of Theorem~\ref{thm:S8}.

\subsection{Sumset lemmas for $W_m = \{0, m, m+1, 2m+1\}$}
For each integer $L \ge 0$, let $L \cdot W_m := \{\mu_1 m + \mu_2(m+1) + \mu_3(2m+1) : \mu_j \in \N,\; \mu_0 + \mu_1 + \mu_2 + \mu_3 = L\}$. Clearly $L \cdot W_m \subseteq (L+1) \cdot W_m$ (as $0 \in W_m$), and swapping $(\mu_0, \mu_1) \leftrightarrow (\mu_3, \mu_2)$ gives the symmetry $L \cdot W_m = L(2m+1) - L \cdot W_m$. Define the \emph{gap triangle}
\[
\mathcal{G}_m := \bigl\{ \alpha m + \beta : 0 \le \alpha \le m - 2,\;\; \alpha + 1 \le \beta \le m - 1 \bigr\} \subseteq [1,\; m^2 - m - 1].
\]

\begin{lemma}\label{lem:sumset}
Let $m \ge 2$ and $L \ge 0$.
\begin{enumerate}
\item An integer $u$ lies in $L \cdot W_m$ if and only if $u = qm + s$ for integers $q, s$ with $0 \le q \le 2L$ and $\max(0, q - L) \le s \le \min(q, L)$.
\item If $x = Qm + R$ for integers $0 \le R \le Q$, then $x \notin \mathcal{G}_m$. In particular, $L \cdot W_m \cap \mathcal{G}_m = \emptyset$ and $L \cdot W_m \cap (L(2m+1) - \mathcal{G}_m) = \emptyset$.
\item For every $L \ge m$, $L \cdot W_m = [0, L(2m+1)] \setminus \bigl(\mathcal{G}_m \cup (L(2m+1) - \mathcal{G}_m)\bigr)$.
\item For every $v \in [0, m^2 - m - 1]$, $v \in \mathcal{G}_m \iff (m^2 - m - 1) - v \notin \mathcal{G}_m$.
\item If $u \in L \cdot W_m$ with $0 \le L \le m - 1$, then $(2m^2 - 1) - u \notin \mathcal{G}_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Given $\mu_0 + \mu_1 + \mu_2 + \mu_3 = L$, set $q = \mu_1 + \mu_2 + 2\mu_3$ and $s = \mu_2 + \mu_3$. Conversely, given $(q, s)$ in the stated range, set $\mu_3 = \max(0, q - L)$, $\mu_2 = s - \mu_3$, $\mu_1 = q - s - \mu_3$, and $\mu_0 = L - \mu_1 - \mu_2 - \mu_3$; all four are nonnegative integers summing to $L$.

(2) Suppose $Qm + R = \alpha m + \beta \in \mathcal{G}_m$ with $0 \le R \le Q$. Since $R \equiv \beta \pmod m$ and $R \ge 0$ while $0 \le \beta \le m - 1$, we have $R \ge \beta$, whence $Qm = \alpha m + \beta - R \le \alpha m$, so $Q \le \alpha < \beta \le R$, contradicting $R \le Q$. The second assertion follows from (1) and the reflection $u \mapsto L(2m+1) - u$.

(3) One inclusion holds by (2). For the converse, take $u \in [0, L(2m+1)] \setminus (\mathcal{G}_m \cup (L(2m+1) - \mathcal{G}_m))$ with $L \ge m$. By reflection $u \mapsto L(2m+1) - u$, assume $u \le Lm + L/2$, and write $u = qm + s$ with $0 \le s \le m - 1$. If $q \le L$, then $s \le q$ holds automatically when $q \ge m - 1$ and follows from $u \notin \mathcal{G}_m$ when $q \le m - 2$; since $q - L \le 0 \le s$, (1) holds. If $q > L$, let $r \ge 0$ be minimal such that $s + r(m+1) \ge q - L$. If $r = 0$, then $0 \le s \le m - 1 < L < q < 2L$ (as $u \le Lm + L/2$), so $(q, s)$ satisfies (1). If $r \ge 1$, minimality gives $r(m+1) \le q - L - s + m$. Setting $q' = q - r$ and $s' = s + rm$, we have $u = q'm + s'$, $s' \ge q' - L$, $q' - s' = q - s - r(m+1) \ge L - m \ge 0$, and
\[
(m+1)s' \le (m+1)s + m(q - L - s + m) = u - mL + m^2 \le \frac{L}{2} + m^2 < (m+1)L
\]
since $(m + \tfrac{1}{2})L \ge m^2 + \tfrac{1}{2}m > m^2$ for $L \ge m$. Thus $s' \le L$, and (1) gives $u \in L \cdot W_m$.

(4) Writing $v = \alpha m + \beta$ with $0 \le \alpha \le m - 2$ and $0 \le \beta \le m - 1$, we have $(m^2 - m - 1) - v = (m - 2 - \alpha)m + (m - 1 - \beta)$, which lies in $\mathcal{G}_m$ iff $m - 1 - \beta \ge m - 1 - \alpha$, i.e., $\beta \le \alpha$, i.e., $v \notin \mathcal{G}_m$.

(5) If $(2m^2 - 1) - u = \alpha m + \beta \in \mathcal{G}_m$, then $u = (2m - 1 - \alpha)m + (m - 1 - \beta)$. Writing $u = q'm + s'$ via (1) gives $0 \le s' \le L \le m - 1 < m$, so uniqueness of Euclidean division by $m$ forces $q' = 2m - 1 - \alpha$ and $s' = m - 1 - \beta$. Hence $L \ge q' - s' = m + (\beta - \alpha) \ge m + 1$, contradicting $L \le m - 1$.
\end{proof}

\begin{lemma}[Exact $(2m+1)$-residue decomposition]\label{lem:Dm}
Let $\mathcal{D}_m := \{c(m+1) : 0 \le c \le m\} \cup \{qm : 1 \le q \le m\} \subseteq [0, m(m+1)]$. Then $\mathcal{D}_m$ is a complete residue system modulo $2m + 1$ invariant under $d_1 \mapsto m(m+1) - d_1$. Moreover, for every integer $u \ge 0$ with $u \notin \mathcal{G}_m$, the unique integer $L$ with $d_1 := L(2m+1) - u \in \mathcal{D}_m$ satisfies $L \ge 0$ and $u \in L \cdot W_m$.
\end{lemma}

\begin{proof}
Since $\gcd(2, 2m+1) = 1$ and multiplying $\mathcal{D}_m$ by $2$ modulo $2m + 1$ yields $\{0, 1, \dots, m\} \cup \{-1, -2, \dots, -m\}$, $\mathcal{D}_m$ is a complete residue system modulo $2m + 1$; invariance under $d_1 \mapsto m(m+1) - d_1$ is immediate since $m(m+1) - c(m+1) = (m-c)(m+1)$ for $0 \le c \le m$ and $m(m+1) - qm = (m+1-q)m$ for $1 \le q \le m$. Clearly $L(2m+1) = u + d_1 \ge 0$ forces $L \ge 0$.
\begin{itemize}
\item If $d_1 = c(m+1)$ ($0 \le c \le m$): when $c \le L$, $u = (L - c)(2m+1) + cm \in L \cdot W_m$. If $c > L$, then $0 \le L < c \le m$, so $\beta := m + L - c \in [0, m - 1]$ and $u = \alpha m + \beta \ge 0$ with $\alpha := 2L - c - 1 \ge 0$ (as $\beta < m$). Then $\alpha \le L - 2 \le m - 3$ and $\alpha + 1 = 2L - c \le \beta$, giving $u \in \mathcal{G}_m$, contradiction.
\item If $d_1 = qm$ ($1 \le q \le m$): when $q \le L$, $u = (L - q)(2m+1) + q(m+1) \in L \cdot W_m$. If $q > L$, then $0 \le L < q \le m$, so $u = \alpha m + L \ge 0$ with $L \in [0, m - 1]$ forces $\alpha := 2L - q \ge 0$, $\alpha \le L - 1 \le m - 2$, and $\alpha + 1 \le L$, giving $u \in \mathcal{G}_m$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Symmetry and exact Frobenius number of $H_8(m)$}

We use the following elementary criterion.

\begin{lemma}[One-Shot Symmetry Criterion]\label{lem:oneshot}
Let $H \subseteq \N$ be a numerical semigroup containing a positive element $g_0$, and suppose $w_{\max} \in H$ satisfies:
\begin{enumerate}
\item[(i)] $F := w_{\max} - g_0 \notin H$;
\item[(ii)] for every residue class modulo $g_0$, there exist $w, w' \in H$ with $w$ in that residue class and $w + w' = w_{\max}$.
\end{enumerate}
Then $H$ is symmetric with exact Frobenius number $F(H) = F$.
\end{lemma}

\begin{proof}
Let $z \in \Z \setminus H$. By (ii), pick $w, w' \in H$ with $w \equiv z \pmod{g_0}$ and $w + w' = w_{\max}$. Since $w \in H$ and $z \notin H$, we cannot have $z \ge w$ (else $z = w + j g_0 \in H$), so $w - g_0 - z = k g_0$ for some integer $k \ge 0$. Hence $F - z = (w_{\max} - g_0) - z = w' + k g_0 \in H$. In particular, no $z > F$ can lie outside $H$ (else $F - z < 0$ would lie in $H \subseteq \N$). Together with (i), this gives $F(H) = F$, and for every $z \in \Z$ at most one of $z, F - z$ lies in $H$ (since $F \notin H$), proving symmetry.
\end{proof}

Set $F := (2m^2 + m) A_m - (2m+1) = 4m^4 + 12m^3 + 11m^2 + m - 1$ and $w_{\max} := F + g_0 = 2m(m+1) A_m - (2m+1)$. Every element of $H_8(m)$ has the form
\[
x(L_0, L_1, u) := \bigl(m L_0 + (m+1) L_1\bigr) A_m + \bigl(u - L_1(m+1)\bigr), \qquad L_0, L_1 \in \N,\quad u \in (L_0 + L_1) \cdot W_m,
\]
since $g_i = m A_m + w$ on Layer~0 and $g_{i+4} = (m+1) A_m + (w - m - 1)$ on Layer~1 for $w \in W_m$.

\begin{lemma}\label{lem:Fnotin}
$F \notin H_8(m)$.
\end{lemma}

\begin{proof}
Suppose $F = x(L_0, L_1, u)$ with $L_0, L_1 \in \N$, $L := L_0 + L_1$, and $u \in L \cdot W_m$. Define $k := (2m^2 + m) - (mL + L_1) \in \Z$, so
\[
mL + L_1 = 2m^2 + m - k, \qquad u = k A_m - (2m+1) + L_1(m+1).
\]
We exclude every integer $k$:
\begin{itemize}
\item $k \le -1$: Since $(m+1)L_1 \le mL + L_1 = 2m^2 + m - k$, we have $u \le k(2m^2+5m+3) + (2m^2 - m - 1 - k) = 2(k+1)m^2 + (5k-1)m + (2k-1) < 0$, impossible.
\item $k \ge 2$: From $mL \le 2m^2 + m - k < 2m^2 + m$, we have $L \le 2m$, hence $L(2m+1) \le 4m^2 + 2m < 4m^2 + 8m + 5 \le 2 A_m - (2m+1) \le u$, impossible.
\item $k = 1$: Here $mL + L_1 = 2m^2 + m - 1$, so $L_1 = qm + (m - 1)$, $L = 2m - q$, and $L_0 = (1 - q)(m+1) \ge 0$, forcing $q \in \{0, 1\}$. For $q = 1$, $u = 4m^2 + 4m + 1 > 4m^2 - 1 = L(2m+1)$, impossible. For $q = 0$, $L = 2m$ and $L(2m+1) - u = m^2 - m - 1 \in \mathcal{G}_m$, contradicting Lemma~\ref{lem:sumset}(2).
\item $k = 0$: Here $mL + L_1 = 2m^2 + m$, so $L_1 = qm$, $L = 2m + 1 - q$, and $L_0 = (2 - q)m + 1 - q \ge 0$, forcing $q \in \{0, 1\}$. For $q = 0$, $u = -(2m+1) < 0$, impossible. For $q = 1$, $u = m^2 - m - 1 \in \mathcal{G}_m$, contradicting Lemma~\ref{lem:sumset}(2). \qedhere
\end{itemize}
\end{proof}

Next we verify condition~(ii) of Lemma~\ref{lem:oneshot} modulo $g_0 = m A_m$. Because $\mathcal{I}_m := [-2m,\, 2m^2 + 3m + 2]$ is a contiguous integer interval of length $2m^2 + 5m + 3 = A_m$, the integers $j A_m + s$ for $(j, s) \in \{0, 1, \dots, m - 1\} \times \mathcal{I}_m$ form the contiguous interval $[-2m,\, m A_m - 2m - 1]$, and hence a complete residue system modulo $m A_m$. Set $U_1 := 3m^2 + 3m + 1$ and $U_2 := 2m^2 - 1$, and note two exact summation identities to $w_{\max}$:
\begin{itemize}
\item \textbf{Regime~I:} For $L_0 \in [0, m+2]$, $j \in [0, m-1]$, $u \in (L_0 + j) \cdot W_m$, and $U_1 - u \in (2m + 1 - L_0 - j) \cdot W_m$,
\[
w = x(L_0, j, u), \qquad w' = x(m + 2 - L_0,\; m - 1 - j,\; U_1 - u) \implies w + w' = w_{\max}.
\]
\item \textbf{Regime~II:} For $L_1 \in [0, 2m]$, $u \in L_1 \cdot W_m$, and $U_2 - u \in (2m - L_1) \cdot W_m$,
\[
w = x(0, L_1, u), \qquad w' = x(0,\; 2m - L_1,\; U_2 - u) \implies w + w' = w_{\max}.
\]
\end{itemize}
Figure~\ref{fig:symmetry} displays the partition of $\{0, \dots, m - 1\} \times \mathcal{I}_m$ into four exhaustive cases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90, >=stealth, font=\footnotesize]

\definecolor{regI}{RGB}{42,157,86}
\definecolor{regIIa}{RGB}{32,110,168}
\definecolor{regIIb}{RGB}{198,82,36}
\definecolor{regNeg}{RGB}{138,79,158}

\fill[regI!16] (0,0) rectangle (10.4, 4.0);

\fill[regIIa!16] (1.35, 4.0) -- (3.75, 4.0) -- (2.30, 1.55) -- (1.92, 2.50) -- cycle;

\fill[regIIa!16] (7.10, 0) -- (10.4, 0) -- (10.4, 0.80) -- (8.85, 2.35) -- (8.25, 2.35) -- cycle;

\fill[regNeg!32] (0, 0) -- (1.15, 0) -- (0, 1.00) -- cycle;

\fill[regIIb!26] (1.15, 0) -- (2.85, 0) -- (1.35, 4.0) -- (0, 4.0) -- (0, 1.00) -- cycle;

\fill[regIIb!26] (7.20, 4.0) -- (10.4, 4.0) -- (10.4, 0.80) -- cycle;

\draw[regNeg!80!black, thick] (1.15, 0) -- (0, 1.00);
\draw[regIIb!85!black, thick, dashed] (2.85, 0) -- (1.35, 4.0);
\draw[regIIb!85!black, thick, dashed] (7.20, 4.0) -- (10.4, 0.80);

\draw[regIIa!80!black, densely dotted, thick] (2.30, 1.55) -- (3.75, 4.0);
\draw[regIIa!80!black, densely dotted, thick] (7.10, 0) -- (8.85, 2.35);

\draw[black, thick] (0, 0) rectangle (10.4, 4.0);

\node[align=center, font=\scriptsize\bfseries, regI!75!black] at (5.05, 2.05) {Case 1a (Regime I)\\[-1pt]{\normalfont $u_1 \in [0, U_1] \setminus (\mathcal{G}_m \cup (U_1-\mathcal{G}_m))$}\\[-1pt]{\normalfont $j \le L \le m+2+j$}};

\node[align=center, font=\tiny, regIIa!85!black] at (2.48, 3.45) {\textbf{1b} ($L<j$)\\[-1pt]Regime II};
\node[align=center, font=\tiny, regIIa!85!black] at (9.18, 0.62) {\textbf{1c}\\[-1pt]$L>m+2+j$\\[-1pt]Regime II};

\node[align=center, font=\scriptsize, regIIb!85!black] at (1.32, 1.75) {\textbf{Case 3}\\[-1pt]$u_1 \in \mathcal{G}_m$\\[-1pt]{\tiny Regime II}};
\node[align=center, font=\scriptsize, regIIb!85!black] at (9.42, 3.22) {\textbf{Case 2}\\[-1pt]{\tiny $u_1 \in U_1 - \mathcal{G}_m$}\\[-1pt]{\tiny Regime II}};

\node[font=\tiny\bfseries, regNeg!80!black, anchor=east, align=right] (c4) at (-0.25, 1.20) {Case 4\\[-1pt]($u_1 < 0$)};
\draw[->, regNeg!80!black, thin] (c4.south east) -- (0.32, 0.40);

\node[below=3pt, font=\scriptsize] at (0, 0) {$-2m$};
\node[below=3pt, font=\scriptsize] at (1.15, 0) {$0$};
\node[below=3pt, font=\scriptsize] at (5.40, -0.45) {shift coordinate $s \in \mathcal{I}_m = [-2m,\; 2m^2+3m+2]$ (length $A_m$)};
\node[below=3pt, font=\scriptsize] at (10.4, 0) {$2m^2+3m+2$};

\node[left=4pt, font=\scriptsize] at (0, 0.14) {$j = 0$};
\node[left=4pt, font=\scriptsize] at (0, 3.86) {$j = m-1$};
\node[rotate=90, font=\scriptsize] at (-2.10, 2.10) {block $j \in \{0,\dots,m-1\}$};

\end{tikzpicture}
\caption{Schematic partition of the complete residue rectangle $\{0,\dots,m-1\} \times \mathcal{I}_m$ modulo $m A_m$ (representing all $m A_m$ residue classes via $j A_m + s$, with $u_1 = s + j(m+1)$) in the One-Shot Symmetry proof for $H_8(m)$. The central bulk is covered by Regime~I pairs $x(L_0, j, u_1) + x(m+2-L_0, m-1-j, U_1 - u_1) = w_{\max}$, while the upper-right gap triangle (Case~2, anchored at the top-right corner $u_1 = U_1$ and disjoint from $j=0$), left gap band (Case~3), negative corner (Case~4, only $j \in \{0,1\}$), and extreme-$L$ wedges (Subcases~1b and~1c) are absorbed by pure Layer-1 Regime~II pairs $x(0, L_1, u) + x(0, 2m - L_1, U_2 - u) = w_{\max}$.}
\label{fig:symmetry}
\end{figure}

\begin{lemma}\label{lem:cover}
For every $(j, s) \in \{0, \dots, m - 1\} \times \mathcal{I}_m$, there exist $w, w' \in H_8(m)$ with $w \equiv j A_m + s \pmod{m A_m}$ and $w + w' = w_{\max}$.
\end{lemma}

\begin{proof}
Set $u_1 := s + j(m+1)$. Since $s \le 2m^2 + 3m + 2$ and $j \le m - 1$, we have $u_1 \le U_1$.

\emph{Case 1: $u_1 \in [0, U_1] \setminus (\mathcal{G}_m \cup (U_1 - \mathcal{G}_m))$.}
Let $L \in \Z$ be the unique integer with $d_1 := L(2m+1) - u_1 \in \mathcal{D}_m$. Because $(2m+1)^2 - U_1 = m(m+1)$, we have $(2m + 1 - L)(2m+1) - (U_1 - u_1) = m(m+1) - d_1 \in \mathcal{D}_m$. By Lemma~\ref{lem:Dm}, $L \ge 0$, $2m + 1 - L \ge 0$, $u_1 \in L \cdot W_m$, and $U_1 - u_1 \in (2m + 1 - L) \cdot W_m$.
\begin{itemize}
\item \emph{Subcase 1a ($j \le L \le m + 2 + j$):} Regime~I with $L_0 = L - j$ and $u = u_1$ gives $w = x(L_0, j, u_1) \equiv j A_m + s \pmod{m A_m}$.
\item \emph{Subcase 1b ($L < j$):} Take Regime~II with $L_1 = j$, $L_1' = 2m - j \ge m + 1$, and $u = u_1$. Since $L < j$, we have $u_1 \in L \cdot W_m \subseteq j \cdot W_m$ and $u_1 \le (m - 2)(2m+1) < U_2$, so $u' := U_2 - u_1 > 0$; by Lemma~\ref{lem:sumset}(5), $u' \notin \mathcal{G}_m$. Writing $u_1 = q_1 m + s_1$ ($0 \le s_1 \le q_1$) by Lemma~\ref{lem:sumset}(1) and $k = m - 1 - j \ge 0$, we have $L_1'(2m+1) - u' = (3 + 2k + q_1)m + (2 + k + s_1) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Thus $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv j A_m + s \pmod{m A_m}$.
\item \emph{Subcase 1c ($L > m + 2 + j$):} Take Regime~II with $L_1 = m + j + 1 \ge m + 1$, $L_1' = m - 1 - j$, and $u = (s - A_m) + L_1(m+1)$. Direct expansion gives $u' := U_2 - u = U_1 - u_1$. Since $L' := 2m + 1 - L < m - 1 - j = L_1'$, we have $u' \in L' \cdot W_m \subseteq L_1' \cdot W_m$ and $u' \le (m - 2)(2m+1) < U_2$, so $u > 0$, $u \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(5), and writing $u' = q_2 m + s_2$ ($0 \le s_2 \le q_2$), $L_1(2m+1) - u = (3 + 2j + q_2)m + (2 + j + s_2) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Thus $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv (j+1) A_m + (s - A_m) = j A_m + s \pmod{m A_m}$.
\end{itemize}

\emph{Case 2: $u_1 \in U_1 - \mathcal{G}_m$.}
Write $x := U_1 - u_1 = \alpha m + \beta \in \mathcal{G}_m$ ($0 \le \alpha \le m - 2$, $\alpha + 1 \le \beta \le m - 1$). Take Regime~II with $L_1 = j + 1$, $L_1' = 2m - j - 1 \ge m$, and $u = (s - A_m) + L_1(m+1) = (m^2 - m - 1) - x$. Since $s \le 2m^2 + 3m + 2$, we have $x \ge (m - 1 - j)(m+1)$, which forces $\alpha \ge m - 2 - j$ (else $\alpha m + \beta \le (m - 2 - j)m - 1 < (m - 1 - j)(m+1)$). Thus $u = (m - 2 - \alpha)m + (m - 1 - \beta) =: q_u m + s_u$ satisfies $0 \le s_u \le q_u \le j < L_1$ (since $q_u - s_u = \beta - \alpha - 1 \ge 0$), so $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(1). Meanwhile $u' = U_2 - u = m^2 + m + x \notin \mathcal{G}_m$, and with $k = m - 1 - j \ge 0$, $L_1'(2m+1) - u' = (1 + 2k + q_u)m + (1 + k + s_u) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Hence $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv (j+1)A_m + (s - A_m) = j A_m + s \pmod{m A_m}$.

\emph{Case 3: $u_1 \in \mathcal{G}_m$.}
Write $u_1 = \alpha m + \beta \in \mathcal{G}_m$. Take Regime~II with $L_1 = m + j \ge m$, $L_1' = m - j$, $u = s + L_1(m+1) = m^2 + m + u_1$, and $u' = U_2 - u = (m^2 - m - 1) - u_1$. Since $s \ge -2m$, we have $u_1 \ge (j - 2)m + j$, forcing $\alpha \ge j - 2$. Thus $u' = (m - 2 - \alpha)m + (m - 1 - \beta) =: q_u m + s_u$ satisfies $0 \le s_u \le q_u \le m - j = L_1'$, so $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(1). Meanwhile $u \ge m^2 + m \implies u \notin \mathcal{G}_m$, and $L_1(2m+1) - u = (1 + 2j + q_u)m + (1 + j + s_u) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Hence $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv j A_m + s \pmod{m A_m}$.

\emph{Case 4: $u_1 < 0$.}
Since $s \ge -2m$, $u_1 = s + j(m+1) < 0$ occurs only for $j \in \{0, 1\}$. Take Regime~II with $L_1 = m + j$, $L_1' = m - j$, and $u = s + (m + j)(m+1) = m^2 + m + u_1$.
\begin{itemize}
\item If $j = 0$ ($s \in [-2m, -1]$): both $u = m^2 + m + s$ and $u' = m^2 - m - 1 - s$ lie in $[m^2 - m,\, m^2 + m - 1] \subseteq m \cdot W_m$ by Lemma~\ref{lem:sumset}(3), since $m(2m+1) - (m^2 + m - 1) = m^2 + 1 > m^2 - m - 1$.
\item If $j = 1$ ($s \in [-2m, -m - 2]$): $u = (m+1)^2 + s \in [m^2 + 1,\, m^2 + m - 1] \subseteq (m+1) \cdot W_m$ by Lemma~\ref{lem:sumset}(3), while $u' = m^2 - 2m - 2 - s \in [m^2 - m,\, m^2 - 2]$ has the explicit form $(m-1)m + s'$ with $0 \le s' \le m - 2$, so $u' \in (m-1) \cdot W_m$ by Lemma~\ref{lem:sumset}(1).
\end{itemize}
In both subcases $w \equiv j A_m + s \pmod{m A_m}$.
\end{proof}

Combining Lemmas~\ref{lem:oneshot}, \ref{lem:Fnotin}, and~\ref{lem:cover} (noting $w_{\max} = w + w' \in H_8(m)$) proves part~(2) of Theorem~\ref{thm:S8}.

\subsection{Lower bound $\rho(H_8(m)) \ge m - 1$ and inductive gluing}\label{subsec:S8_rho}

For each $k \in \{1, 2, \dots, m - 1\}$, consider the element
\[
b_k(m) := (m + 1 - k)\, g_1 + k\, g_5 = (m+1) a_m + k D_m + m(m+1).
\]
Since $(m+1)m = 0 + m(m+1)$, we also have the disjoint factorization
\[
b_k(m) = g_0 + (m - k)\, g_2 + k\, g_6.
\]
Let $b_k(m) = \sum_{i=0}^3 c_i (a_m + w_i) + \sum_{i=0}^3 e_i (a_m + D_m + w_i)$ be any factorization in $H_8(m)$, with total length $L := \sum (c_i + e_i)$ and Layer-1 count $L_1 := \sum e_i$ (where $w_0 = 0, w_1 = m, w_2 = m+1, w_3 = 2m+1$).
\begin{enumerate}
\item \emph{Exact length $L = m + 1$:} Direct expansion yields $(m+2) g_0 - b_k(m) = (m - k) D_m > 0$ and $b_k(m) - m g_7 = 2m^2 + 5m + 2 + (k - 1) D_m > 0$, forcing $L = m + 1$.
\item \emph{Exact $L_1 = k$ and weight sum $u = m(m+1)$:} Subtracting $(m+1) a_m$ gives $L_1 D_m + \sum_{i=0}^3 \nu_i w_i = k D_m + m(m+1)$, where $\nu_i := c_i + e_i$. Since $0 \le \sum \nu_i w_i \le (m+1)(2m+1) = 2m^2 + 3m + 1 < 2(m+1)^2 = D_m$ and $0 < m(m+1) < D_m$, uniqueness of Euclidean division by $D_m$ forces $L_1 = k$ and $\sum_{i=0}^3 \nu_i w_i = m(m+1)$.
\item \emph{Disjointness:} Reducing $\nu_1 m + \nu_2(m+1) + \nu_3(2m+1) = m(m+1)$ modulo $m$ gives $\nu_2 + \nu_3 \equiv 0 \pmod m$. Since $0 \le \nu_2 + \nu_3 \le m + 1$ and $m \ge 2$ (so $2m > m + 1$), either $\nu_2 + \nu_3 = 0$, giving $(\nu_0, \nu_1, \nu_2, \nu_3) = (0, m+1, 0, 0)$ (support $\subseteq \{g_1, g_5\}$), or $\nu_2 + \nu_3 = m$, giving $(\nu_0, \nu_1, \nu_2, \nu_3) = (1, 0, m, 0)$ (support $\subseteq \{g_0, g_2, g_4, g_6\}$).
\end{enumerate}
Thus each of the $m - 1$ strictly increasing elements $b_1(m) < \dots < b_{m-1}(m)$ has $c(b_k(m)) \ge 2$. By~\eqref{eq:rosales}, $\rho(H_8(m)) \ge m - 1$, proving part~(3) of Theorem~\ref{thm:S8}.

Finally, for the inductive gluing $H_{e+1}(m) = 2 H_e(m) + \N d_e(m)$ ($e \ge 8$): at $e = 8$, $d_8(m) = g_1 + g_2 = 2a_m + 2m + 1$ is odd and a sum of two minimal generators of $H_8(m)$. Inductively, if $\msg(H_e(m))$ has size $e$ and $d_e(m)$ is odd and a sum of two minimal generators of $H_e(m)$, then $d_e(m) \notin 2 H_e(m)$ by parity; and if $2x = 2s + k d_e(m)$ for some $x \in \msg(H_e(m))$, $s \in H_e(m)$, and $k \ge 1$, then parity forces $k = 2j \ge 2$, giving $x = s + j d_e(m)$, impossible because $d_e(m)$ is a sum of two minimal generators of $H_e(m)$. Hence $\msg(H_{e+1}(m)) = (2 \cdot \msg(H_e(m))) \cup \{d_e(m)\}$ has exact cardinality $e + 1$, and $d_{e+1}(m) = 2\min(H_e(m) \setminus \{0\}) + d_e(m)$ is again odd and a sum of two minimal generators of $H_{e+1}(m)$. By the gluing theorem~\cite{D76,R97,RGS09}, each step preserves symmetry and satisfies $\rho(H_{e+1}(m)) = \rho(H_e(m)) + 1$. This completes the proof of Theorem~\ref{thm:S8}. \qed

\section{Simultaneous Divergence of All Interior Betti Numbers for $e \ge 8$}\label{sec:allbetti}

Fix an arbitrary field $\kk$ and an integer $m \ge 2$. Write $\mathcal{C} := \{(L, L_1, c_1, c_2) \in \N^4 : 0 \le L_1, c_1, c_2 \le L\}$, define the coordinate-sum map $\sigma : \N^8 \to \mathcal{C}$ by
\[
\sigma(z_0, \dots, z_7) := \Bigl(\sum_{i=0}^7 z_i,\;\; \sum_{i=0}^7 \epsilon_3(i) z_i,\;\; \sum_{i=0}^7 \epsilon_1(i) z_i,\;\; \sum_{i=0}^7 \epsilon_2(i) z_i\Bigr),
\]
and set $\Psi(L, L_1, c_1, c_2) := L a_m + L_1 D_m + c_1 m + c_2(m+1)$, so $\sum_{i=0}^7 z_i g_i = \Psi(\sigma(z))$.

\begin{lemma}[Cone-fiber criterion for $\Delta_h$]\label{lem:conefiber}
The map $\sigma : \N^8 \to \mathcal{C}$ is surjective. Consequently, indexing the divisor complex $\Delta_h$ on $\{0, \dots, 7\}$, for every $h \in H_8(m)$ and every subset $I \subseteq \{0, \dots, 7\}$, writing $\chi_I \in \{0, 1\}^8$ for the indicator vector of $I$ and $z_I := \sigma(\chi_I) = (|I|, L_1(I), c_1(I), c_2(I))$, we have
\[
I \in \Delta_h \iff \exists\, p \in \Psi^{-1}(h) \cap \mathcal{C} \text{ such that } p - z_I \in \mathcal{C}.
\]
\end{lemma}

\begin{proof}
Given $p = (L, L_1, c_1, c_2) \in \mathcal{C}$, define the $L$ Boolean-cube vertices $v^{(j)} := (\mathbf{1}[j > L - c_1],\, \mathbf{1}[j > L - c_2],\, \mathbf{1}[j > L - L_1]) \in \{0, 1\}^3$ ($1 \le j \le L$), where $\mathbf{1}[\cdot] \in \{0, 1\}$ is the predicate indicator, and let $e_v \in \N^8$ denote the standard basis vector indexed by $v \in \{0, 1\}^3$. Their coordinate sums equal $(c_1, c_2, L_1)$, so $\sigma(\sum_{j=1}^L e_{v^{(j)}}) = p$, proving surjectivity. For the equivalence: if $h - \sum_{j \in I} g_j = \sum_{i=0}^7 w_i g_i$ with $w \in \N^8$, then $p := \sigma(w + \chi_I) \in \Psi^{-1}(h) \cap \mathcal{C}$ satisfies $p - z_I = \sigma(w) \in \mathcal{C}$. Conversely, if $p \in \Psi^{-1}(h) \cap \mathcal{C}$ and $p - z_I \in \mathcal{C}$, surjectivity gives $w \in \N^8$ with $\sigma(w) = p - z_I$, so $\sum w_i g_i = \Psi(p - z_I) = h - \sum_{j \in I} g_j \in H_8(m)$.
\end{proof}

We now construct two explicit families of degrees in $H_8(m)$ whose divisor complexes have nonvanishing $\widetilde{H}_1$ and $\widetilde{H}_2$ (Figure~\ref{fig:mayer_vietoris}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92, >=stealth, font=\footnotesize]

\definecolor{colU1}{RGB}{201,58,52}
\definecolor{colU2}{RGB}{32,110,168}
\definecolor{colInt}{RGB}{42,157,86}

\begin{scope}[shift={(0,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (2.2, 3.55) {$\Delta_{y_1(L_1)}$ ($2 \le L_1 \le m-1$):\\[-1pt]{\normalfont $U_1 \cap U_2 = \{\emptyset, \{0\}, \{4\}\} \cong S^0 \implies \widetilde{H}_1 \cong \Bbbk$}};

  \coordinate (v0) at (1.55, 2.25);
  \coordinate (v4) at (1.55, 0.55);
  \coordinate (v1) at (0.15, 1.40);
  \coordinate (v5) at (0.88, 1.40);
  \coordinate (v2) at (3.65, 2.40);
  \coordinate (v6) at (3.65, 0.40);

  \fill[colU1!18] (v0)--(v1)--(v5)--cycle;
  \fill[colU1!18] (v4)--(v1)--(v5)--cycle;
  \fill[colU2!16] (v0)--(v2)--(v6)--(v4)--cycle;

  \draw[colU1, thick] (v0)--(v1)--(v4)--(v5)--(v0);
  \draw[colU1, thick] (v1)--(v5);
  \draw[colU2, thick] (v0)--(v2)--(v6)--(v4)--(v0);
  \draw[colU2, dashed] (v0)--(v6);
  \draw[colU2, dashed] (v4)--(v2);

  \foreach \pt/\lbl/\pos/\col in {
    v1/{$1$}/{left}/colU1,
    v5/{$5$}/{below}/colU1,
    v2/{$2$}/{right}/colU2,
    v6/{$6$}/{right}/colU2%
  } {
    \filldraw[fill=\col, draw=black, thick] (\pt) circle (2.5pt);
    \node[\pos=2.5pt, font=\scriptsize] at (\pt) {\lbl};
  }
  \filldraw[fill=colInt, draw=black, line width=1pt] (v0) circle (3.5pt);
  \node[above=3pt, font=\scriptsize\bfseries, colInt!80!black] at (v0) {$0$};
  \filldraw[fill=colInt, draw=black, line width=1pt] (v4) circle (3.5pt);
  \node[below=3pt, font=\scriptsize\bfseries, colInt!80!black] at (v4) {$4$};

  \node[font=\scriptsize, colU1!85!black, anchor=east] at (1.15, 2.75) {$U_1$ (cone, apex $1$)};
  \node[font=\scriptsize, colU2!85!black, anchor=west] at (2.40, 2.82) {$U_2$ ($3$-simplex)};
  \node[font=\scriptsize\bfseries, colInt!80!black, align=center] at (1.80, -0.35) {$U_1 \cap U_2 \cong S^0$ (two isolated vertices)};
\end{scope}

\begin{scope}[shift={(7.1,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (2.3, 3.55) {$\Delta_{y_2(L_1)}$ ($3 \le L_1 \le m-1$):\\[-1pt]{\normalfont $U_1 \cap U_2 = C_4(\{0,1,4,5\}) \implies \widetilde{H}_2 \cong \Bbbk$}};

  \coordinate (c0) at (2.3, 2.55);
  \coordinate (c1) at (0.75, 1.40);
  \coordinate (c4) at (2.3, 0.25);
  \coordinate (c5) at (3.85, 1.40);

  \fill[colU1!12] (c0)--(c1)--(c5)--cycle;
  \fill[colU1!12] (c4)--(c1)--(c5)--cycle;

  \draw[colU1, dashed, thick] (c1)--(c5);
  \draw[colU2, dashed, thick] (c0) to[bend left=14] (c4);
  \node[font=\tiny, colU1, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt] at (1.88, 1.62) {in $U_1$ only};
  \node[font=\tiny, colU2, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt] at (2.30, 0.88) {in $U_2$ only};

  \draw[colInt, line width=2.4pt] (c0)--(c1)--(c4)--(c5)--cycle;

  \foreach \pt/\lbl/\pos in {
    c0/{$0$}/{above},
    c1/{$1$}/{left},
    c4/{$4$}/{below},
    c5/{$5$}/{right}%
  } {
    \filldraw[fill=colInt, draw=black, line width=1pt] (\pt) circle (3.5pt);
    \node[\pos=3pt, font=\scriptsize\bfseries, colInt!80!black] at (\pt) {\lbl};
  }

  \node[font=\scriptsize\bfseries, colInt!80!black, align=center] at (2.3, -0.35) {$U_1 \cap U_2 = C_4$ (hollow $4$-cycle)};
\end{scope}

\end{tikzpicture}
\caption{Mayer--Vietoris mechanism proving simultaneous divergence of $b_2(\Bbbk[H_8(m)])$ and $b_3(\Bbbk[H_8(m)])$. Both subcomplexes $U_1$ (cone with apex~$1$) and $U_2$ (cone with apex~$0$) are contractible. \textbf{Left:} For each $y_1(L_1)$ ($2 \le L_1 \le m-1$), the intersection $U_1 \cap U_2$ consists of the two isolated vertices $\{0\}$ and $\{4\}$ ($S^0$), creating a $1$-dimensional loop and yielding $\widetilde{H}_1(\Delta_{y_1(L_1)}; \Bbbk) \cong \Bbbk$. \textbf{Right:} For each $y_2(L_1)$ ($3 \le L_1 \le m-1$), diagonal $\{1,5\}$ belongs only to $U_1$ (since $|I \cap \{1,3,5,7\}| \le 1$ in $U_2$) and diagonal $\{0,4\}$ belongs only to $U_2$ (since $|I \cap \{0,4\}| \le 1$ in $U_1$), leaving the hollow $4$-cycle $C_4$ as $U_1 \cap U_2$, which creates a $2$-dimensional cavity and yields $\widetilde{H}_2(\Delta_{y_2(L_1)}; \Bbbk) \cong \Bbbk$.}
\label{fig:mayer_vietoris}
\end{figure}

\begin{lemma}[{Lower bound $b_2(\kk[H_8(m)]) \ge m - 2$}]\label{lem:b2}
For every $m \ge 3$ and every integer $L_1 \in \{2, 3, \dots, m - 1\}$, the element
\[
y_1(L_1) := (m + 2) a_m + L_1 D_m + m(m+1) \in H_8(m)
\]
satisfies $\beta_{2, y_1(L_1)}(\kk[H_8(m)]) = 1$. Hence $b_2(\kk[H_8(m)]) \ge m - 2$ for all $m \ge 2$.
\end{lemma}

\begin{proof}
For $m = 2$ the bound $b_2 \ge 0$ is trivial; assume $m \ge 3$ and fix $2 \le L_1 \le m - 1$. Let $p = (L', L_1', c_1', c_2') \in \Psi^{-1}(y_1(L_1)) \cap \mathcal{C}$ and $u' := c_1' m + c_2'(m+1) \in [0, L'(2m+1)]$.
Since $L_1 D_m + m(m+1) \le (m-1)D_m + m(m+1) < m D_m + m(m+1) = a_m$, we have $y_1(L_1) < (m+3)a_m$, forcing $L' \le m + 2$. Conversely,
\[
y_1(L_1) - (m+1) g_7 = (L_1 - 1) D_m - (m+1) \ge D_m - (m+1) = 2(m+1)^2 - (m+1) > 0,
\]
forcing $L' \ge m + 2$, so $L' = m + 2$. Then $L_1' D_m + u' = L_1 D_m + m(m+1)$. If $L_1' \ge L_1 + 1$, then $u' \le m(m+1) - D_m < 0$; if $L_1' \le L_1 - 1$, then $u' \ge D_m + m(m+1) = 3m^2 + 5m + 2 > 2m^2 + 5m + 2 = (m+2)(2m+1)$, impossible. Hence $L_1' = L_1$ and $c_1' m + c_2'(m+1) = m(m+1)$. Reducing modulo $m + 1$ gives $(m+1) \mid c_1' \in [0, m+2]$, so $c_1' \in \{0, m+1\}$, yielding exactly two points in $\Psi^{-1}(y_1(L_1)) \cap \mathcal{C}$:
\[
p_0 = (m + 2,\; L_1,\; 0,\; m), \qquad p_1 = (m + 2,\; L_1,\; m + 1,\; 0).
\]
By Lemma~\ref{lem:conefiber}, $\Delta_{y_1(L_1)} = U_1 \cup U_2$, where:
\begin{itemize}
\item $p_0 - z_I \in \mathcal{C}$ requires $c_1(I) = 0$, i.e., $I \subseteq \{0, 2, 4, 6\}$. Conversely, every such $I$ has $|I| \le 4 < m + 2$, $L_1(I) \le 2 \le L_1$, $|I| - L_1(I) \le 2 < 3 \le (m+2) - L_1$, $c_2(I) \le 2 < m$, and $|I| - c_2(I) \le 2 = (m+2) - m$, so $p_0 - z_I \in \mathcal{C}$. Thus $U_2 = 2^{\{0, 2, 4, 6\}}$ (a $3$-simplex).
\item $p_1 - z_I \in \mathcal{C}$ requires $c_2(I) = 0$ ($I \subseteq \{0, 1, 4, 5\}$) and $(m+1) - c_1(I) \le (m+2) - |I|$, i.e., $|I \cap \{0, 4\}| \le 1$, so $I \subseteq \{0, 1, 5\}$ or $I \subseteq \{1, 4, 5\}$. Every such $I$ has $|I| \le 3$, $L_1(I) \le 2 \le L_1$, $|I| - L_1(I) \le 2 < (m+2) - L_1$, and $c_1(I) \le 2 < m + 1$, so $U_1 = 2^{\{0, 1, 5\}} \cup 2^{\{1, 4, 5\}}$.
\end{itemize}
Both $U_1$ (a cone with apex $1$) and $U_2$ (a cone with apex $0$) are contractible, while $U_1 \cap U_2 = \{\emptyset, \{0\}, \{4\}\} \cong S^0$. The reduced Mayer--Vietoris exact sequence for $\Delta_{y_1(L_1)} = U_1 \cup U_2$ gives
\[
\widetilde{H}_1(\Delta_{y_1(L_1)}; \kk) \cong \widetilde{H}_0(U_1 \cap U_2; \kk) \cong \kk.
\]
By~\eqref{eq:cmbh}, $\beta_{2, y_1(L_1)}(\kk[H_8(m)]) = 1$. Summing over the $m - 2$ strictly increasing elements $y_1(2) < \dots < y_1(m-1)$ gives $b_2(\kk[H_8(m)]) \ge m - 2$.
\end{proof}

\begin{lemma}[{Lower bound $b_3(\kk[H_8(m)]) \ge m - 3$}]\label{lem:b3}
For every $m \ge 4$ and every integer $L_1 \in \{3, 4, \dots, m - 1\}$, the element
\[
y_2(L_1) := y_1(L_1) + g_1 = (m + 3) a_m + L_1 D_m + m(m+2) \in H_8(m)
\]
satisfies $\beta_{3, y_2(L_1)}(\kk[H_8(m)]) = 1$. Hence $b_3(\kk[H_8(m)]) \ge m - 3$ for all $m \ge 2$.
\end{lemma}

\begin{proof}
For $m \in \{2, 3\}$ the bound $b_3 \ge m - 3$ is trivial; assume $m \ge 4$ and fix $3 \le L_1 \le m - 1$. Let $p = (L', L_1', c_1', c_2') \in \Psi^{-1}(y_2(L_1)) \cap \mathcal{C}$ and $u' := c_1' m + c_2'(m+1)$.
Since $L_1 D_m + m(m+2) \le (m-1)D_m + m(m+2) = a_m - (2m^2 + 3m + 2) < a_m$, we have $L' \le m + 3$. Conversely,
\[
y_2(L_1) - (m+2) g_7 = (L_1 - 2) D_m - 2(m+1) \ge D_m - 2(m+1) = 2m(m+1) > 0,
\]
forcing $L' = m + 3$. Then $L_1' D_m + u' = L_1 D_m + m(m+2)$. If $L_1' \ge L_1 + 1$, then $u' \le m(m+2) - D_m < 0$; if $L_1' \le L_1 - 1$, then $u' \ge D_m + m(m+2) = 3m^2 + 6m + 2 > 2m^2 + 7m + 3 = (m+3)(2m+1)$ (difference $m^2 - m - 1 \ge 11 > 0$ for $m \ge 4$), impossible. Hence $L_1' = L_1$ and $c_1' m + c_2'(m+1) = m + m(m+1)$. Reducing modulo $m + 1$ gives $c_1' \equiv 1 \pmod{m+1}$ with $0 \le c_1' \le m + 3$, yielding exactly two points in $\Psi^{-1}(y_2(L_1)) \cap \mathcal{C}$:
\[
q_0 = (m + 3,\; L_1,\; 1,\; m), \qquad q_1 = (m + 3,\; L_1,\; m + 2,\; 0).
\]
By Lemma~\ref{lem:conefiber}, $\Delta_{y_2(L_1)} = U_1 \cup U_2$, where:
\begin{itemize}
\item $q_0 - z_I \in \mathcal{C}$ requires $c_1(I) \le 1$, i.e., $|I \cap \{1, 3, 5, 7\}| \le 1$, so $I \subseteq \{0, 2, 4, 6\} \cup \{j\}$ for some $j \in \{1, 3, 5, 7\}$. Every such $I$ satisfies $|I| \le 5 < m + 3$, $L_1(I) \le 3 \le L_1$, $|I| - L_1(I) \le 3 < 4 \le (m+3) - L_1$, $c_1(I) \le 1$, $|I| - c_1(I) \le 4 < m + 2$, $c_2(I) \le 3 < m$ (as $m \ge 4$), and $|I| - c_2(I) \le 3 = (m+3) - m$. Thus $U_2 = \bigcup_{j \in \{1, 3, 5, 7\}} 2^{\{0, 2, 4, 6, j\}}$.
\item $q_1 - z_I \in \mathcal{C}$ requires $c_2(I) = 0$ ($I \subseteq \{0, 1, 4, 5\}$) and $|I \cap \{0, 4\}| \le 1$, with all remaining bounds automatic for $m \ge 4$ and $3 \le L_1 \le m - 1$. Thus $U_1 = 2^{\{0, 1, 5\}} \cup 2^{\{1, 4, 5\}}$.
\end{itemize}
Again $U_1$ (cone with apex $1$) and $U_2$ (cone with apex $0$) are contractible. A subset $I$ lies in $U_1 \cap U_2$ iff $I \subseteq \{0, 1, 4, 5\}$, $|I \cap \{0, 4\}| \le 1$, and $|I \cap \{1, 5\}| \le 1$---precisely the $4$-cycle $C_4$ with vertices $\{0, 1, 4, 5\}$ and edges $\{0, 1\}, \{1, 4\}, \{4, 5\}, \{5, 0\}$. By reduced Mayer--Vietoris,
\[
\widetilde{H}_2(\Delta_{y_2(L_1)}; \kk) \cong \widetilde{H}_1(C_4; \kk) \cong \kk,
\]
so $\beta_{3, y_2(L_1)}(\kk[H_8(m)]) = 1$ by~\eqref{eq:cmbh}. Summing over $y_2(3) < \dots < y_2(m-1)$ gives $b_3(\kk[H_8(m)]) \ge m - 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allbetti}]
By Theorem~\ref{thm:S8} and Kunz's theorem~\cite{K70}, $\kk[H_8(m)]$ is a $1$-dimensional Gorenstein domain of codimension $7$ over $\kk$, so $b_0 = b_7 = 1$ and $b_i = b_{7-i}$ for $0 \le i \le 7$. Together with Theorem~\ref{thm:S8}(3) ($b_1 = \rho \ge m - 1$) and Lemmas~\ref{lem:b2} and~\ref{lem:b3}, this establishes~(1).

For~(2), at each gluing step $H_{e+1}(m) = 2 H_e(m) + \N d_e(m)$, let $M_e \in R = \kk[x_0, \dots, x_{e-1}]$ be a monomial of degree $d_e(m)$ in $H_e(m)$ (so $\deg(M_e) \ge 2$ in the standard polynomial grading, as $d_e(m) \notin \{0\} \cup \msg(H_e(m))$). By Section~\ref{sec:prelim}, the defining ideal of $\kk[H_{e+1}(m)]$ in $R' = R[z]$ is $I_{H_{e+1}(m)} = I_{H_e(m)} R' + (z^2 - M_e)$. Since $\kk[H_e(m)][z] \cong R'/I_{H_e(m)} R'$ is a domain and $z^2 - M_e$ is monic in $z$, $z^2 - M_e$ is a nonzerodivisor on $\kk[H_e(m)][z]$. Therefore, if $\mathbb{F}_\bullet$ is a minimal graded free $R$-resolution of $\kk[H_e(m)]$, the tensor product $\mathbb{F}_\bullet \otimes_R (0 \to R' \xrightarrow{\,z^2 - M_e\,} R' \to 0)$ is a graded free $R'$-resolution of $\kk[H_{e+1}(m)]$ (see also~\cite{GS19}). It is minimal because all differential entries of $\mathbb{F}_\bullet$ lie in $\mathfrak{m}_R \subset \mathfrak{m}_{R'}$ and $z^2 - M_e \in \mathfrak{m}_{R'}$. Hence $b_i(\kk[H_{e+1}(m)]) = b_i(\kk[H_e(m)]) + b_{i-1}(\kk[H_e(m)])$, and induction on $e - 8 \ge 0$ gives the binomial convolution formula in~(2).

Finally, given $e \ge 8$ and $1 \le i \le e - 2$, the integer interval $[i - (e - 8),\, i]$ has left endpoint $i - e + 8 \le 6$ and right endpoint $i \ge 1$, so it contains some $k = i - j_0 \in \{1, 2, 3, 4, 5, 6\}$ with $0 \le j_0 \le e - 8$. By part~(1) and Gorenstein symmetry, $b_k(\kk[H_8(m)]) \ge m - 3$, so $b_i(\kk[H_e(m)]) \ge \binom{e-8}{j_0} b_k(\kk[H_8(m)]) \ge m - 3 \to \infty$, while $b_0 = b_{e-1} = 1$. Since every symmetric numerical semigroup is almost symmetric and nearly Gorenstein, this refutes both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 in every interior degree $1 \le i \le e - 2$ for all $e \ge 8$.
\end{proof}

\section{Quadratic Uniform Boundedness in Embedding Dimension $5$}\label{sec:e5quad}

Throughout Sections~\ref{sec:e5quad} and~\ref{sec:S5_60}, let $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ be any numerical semigroup of embedding dimension $5$ and Cohen--Macaulay type $t = t(S) = |\PF(S)| \ge 1$.

\subsection{Pure-$5$ and non-redundant support-partition accounting}
For each $i \in \{1, \dots, 5\}$, let $\alpha_i := \min\{k \in \Z_{\ge 1} : k n_i \in \langle n_j : j \ne i \rangle\}$ and put $P := \{\alpha_1 n_1, \dots, \alpha_5 n_5\} \subseteq \Betti(S)$. Let $\mathcal{P}_{2,3}$ be the set of $10$ unordered $(2, 3)$ partitions $\sigma = (A, A^c)$ of $\{1, \dots, 5\}$ ($|A| = 2$), and let $\mathcal{P}_{2,2}$ be the set of $15$ unordered $(2, 2)$ partitions $\pi = (A, B)$ of $4$-element subsets of $\{1, \dots, 5\}$ ($|A| = |B| = 2$, $A \cap B = \emptyset$).

For each $\sigma = (A, A^c) \in \mathcal{P}_{2,3}$, let $\mathcal{N}_\sigma \subseteq \Betti(S)$ be the set of Betti elements admitting factorizations of full support $A$ and full support $A^c$ in distinct connected components of $\nabla_h$. For each $\pi = (A, B) \in \mathcal{P}_{2,2}$ omitting $m_\pi \in \{1, \dots, 5\} \setminus (A \cup B)$, let $\mathcal{M}_\pi \subseteq \Betti(S)$ be the set of Betti elements admitting factorizations of full support $A$ and full support $B$ in distinct components of $\nabla_h$, and define the \emph{non-redundant} $(2, 2)$ Betti set
\[
\Mcirc_{(A, B)} := \mathcal{M}_{(A, B)} \setminus \bigl(\mathcal{N}_{(A,\, B \cup \{m_\pi\})} \cup \mathcal{N}_{(B,\, A \cup \{m_\pi\})}\bigr).
\]

\begin{lemma}[Pure-$5$ Betti accounting]\label{lem:pure5}
For every $5$-generated numerical semigroup $S$,
\[
\rho(S) \le 5 + \sum_{\pi \in \mathcal{P}_{2,2}} |\Mcirc_\pi| + \sum_{\sigma \in \mathcal{P}_{2,3}} |\mathcal{N}_\sigma|.
\]
\end{lemma}

\begin{proof}
Consider any $h \in \Betti(S)$.
\begin{itemize}
\item If $h \in P$, let $s(h) \ge 1$ be the number of components of $\nabla_h$ whose union of supports is a singleton $\{i\}$ (each $i \in \{1, \dots, 5\}$ forms a singleton component of $\nabla_h$ iff $h = \alpha_i n_i$ by minimality of $\alpha_i$, so $\sum_{h \in P} s(h) = 5$), and let $p(h) \ge 0$ be the number of components of $\nabla_h$ whose support union has size at least $2$. Since distinct components have disjoint support unions inside $\{1, \dots, 5\}$, we have $s(h) + 2p(h) \le 5$. If $p(h) \le 1$, then $c(h) - 1 = s(h) + p(h) - 1 \le s(h)$. If $p(h) = 2$, then $s(h) = 1$, $c(h) - 1 = 2 = s(h) + 1$, and up to relabeling the three components have support unions $\{5\}$, $\{1, 2\}$, and $\{3, 4\}$; hence $h$ admits no full-support $\{1, 2, 5\}$- or $\{3, 4, 5\}$-factorization (which would connect $\{5\}$ to $\{1, 2\}$ or $\{3, 4\}$), so $h \in \Mcirc_{(\{1,2\},\{3,4\})}$.
\item If $h \notin P$, every component $C$ of $\nabla_h$ contains a factorization of support size at least $2$: if $a e_i \in C$, then $h \notin P$ and $c(h) \ge 2$ force $a > \alpha_i$, so replacing $\alpha_i n_i$ by a factorization outside $\{i\}$ yields a factorization in $C$ of support size $\ge 2$. Since $2c(h) \le 5$, we have $c(h) = 2$, $c(h) - 1 = 1$, and the two components have support-union sizes either $(2, 2)$ or $(2, 3)$: if $h$ admits full-support $(2, 3)$ factorizations in its two components then $h \in \mathcal{N}_\sigma$ for some $\sigma$; otherwise each component contains a support-size-$2$ factorization (if a component has support union $\{3, 4, 5\}$ with no full-support $\{3, 4, 5\}$-factorization, it still contains a support-size-$2$ factorization), placing $h \in \Mcirc_\pi$ for some $\pi$.
\end{itemize}
Summing $c(h) - 1$ over all $h \in \Betti(S)$ via~\eqref{eq:rosales} yields the stated inequality.
\end{proof}

\subsection{Shared mixed-union order machinery}
Without loss of generality, fix an ordered $(2, 2)$ partition $\pi = (\{1, 2\}, \{3, 4\})$ (whose second block combines with the omitted generator $5$ to form the adjacent $(2, 3)$ partition $\sigma = (\{1, 2\}, \{3, 4, 5\})$), and define the \emph{mixed disjoint union}
\[
\mathcal{U}_{(\{1,2\},\{3,4\})} := \Mcirc_{(\{1,2\},\{3,4\})} \sqcup \mathcal{N}_{(\{1,2\},\{3,4,5\})}
\]
(disjoint by definition of $\Mcirc$). For each $h \in \mathcal{U}_{(\{1,2\},\{3,4\})}$, let $h = a_h n_1 + b_h n_2$ ($a_h, b_h \ge 1$) be the unique factorization of $h$ with \emph{$a_h \ge 1$ minimal among all support-$\{1, 2\}$ factorizations of $h$}, and choose any factorization $h = c_h n_3 + d_h n_4 + e_h n_5$ in a distinct component of $\nabla_h$ with $c_h, d_h \ge 1$ and $e_h = 0$ if $h \in \Mcirc_\pi$, $e_h \ge 1$ if $h \in \mathcal{N}_\sigma$.

Notice that $\{(a_h, b_h) : h \in \mathcal{U}_\pi\}$ is a strict antichain in $\Z_{\ge 1}^2$: if $a_h \le a_{h'}$ and $b_h \le b_{h'}$ for distinct $h, h' \in \mathcal{U}_\pi$, then $h' = (a_{h'} - a_h)n_1 + (b_{h'} - b_h)n_2 + c_h n_3 + d_h n_4 + e_h n_5$ connects the $\{1, 2\}$-component of $\nabla_{h'}$ to $\{3, 4\}$, contradiction (regardless of whether $h, h'$ lie in $\Mcirc_\pi$ or $\mathcal{N}_\sigma$).

Furthermore, for every $h \in \mathcal{U}_\pi$ and every cross-pair $(\alpha, \beta) \in \{1, 2\} \times \{3, 4\}$, we have $h - n_\alpha - n_\beta \notin S$ (else adding $n_\alpha + n_\beta$ bridges the two components of $\nabla_h$). Hence there exist four pseudo-Frobenius numbers $f_u(h), f_p(h), f_q(h), f_v(h) \in \PF(S)$ (not necessarily distinct) such that
\[
f_u(h) - h + n_1 + n_3 \in S,\quad f_p(h) - h + n_1 + n_4 \in S,\quad f_q(h) - h + n_2 + n_3 \in S,\quad f_v(h) - h + n_2 + n_4 \in S.
\]
Suppose $h_1, \dots, h_N \in \mathcal{U}_\pi$ are $N$ distinct elements ordered strictly by decreasing $a$:
\[
a_1 > a_2 > \dots > a_N \ge 1, \qquad 1 \le b_1 < b_2 < \dots < b_N
\]
(with \emph{no} ordering assumption on $c_k, d_k, e_k$). Whenever $h_1, \dots, h_N$ share a common $f_u \in \PF(S)$, pick any factorization $u^{(k)} \in Z(f_u - h_k + n_1 + n_3)$ for each $k$; since $h_k - n_1, h_k - n_3 \in S$ and $f_u \notin S$, we have $u_1^{(k)} = u_3^{(k)} = 0$. Write $U_k := u_5^{(k)} \ge 0$, giving two exact representations of $f_u$:
\begin{align*}
f_u^{\mathrm{A}}(k) &= (a_k - 1)n_1 + (b_k + u_2^{(k)})n_2 - n_3 + u_4^{(k)} n_4 + U_k n_5,\\
f_u^{\mathrm{B}}(k) &= -n_1 + u_2^{(k)} n_2 + (c_k - 1)n_3 + (d_k + u_4^{(k)})n_4 + (e_k + U_k)n_5.
\end{align*}
Similarly, whenever $f_p, f_q, f_v \in \PF(S)$ are shared on $h_1, \dots, h_N$, pick factorizations $p^{(k)} \in Z(f_p - h_k + n_1 + n_4)$ ($p_1^{(k)} = p_4^{(k)} = 0$, $P_k := p_5^{(k)}$), $q^{(k)} \in Z(f_q - h_k + n_2 + n_3)$ ($q_2^{(k)} = q_3^{(k)} = 0$, $Q_k := q_5^{(k)}$), and $v^{(k)} \in Z(f_v - h_k + n_2 + n_4)$ ($v_2^{(k)} = v_4^{(k)} = 0$, $V_k := v_5^{(k)}$), with analogous A- and B-forms.

\begin{lemma}[Ordering-free step bounds]\label{lem:stepbounds}
For every $1 \le i < j \le N$, whenever the corresponding pseudo-Frobenius element is shared on $h_1, \dots, h_N$, we have
\[
u_2^{(i)},\; p_2^{(i)} < b_j - b_i \qquad \text{and} \qquad q_1^{(j)},\; v_1^{(j)} < a_i - a_j.
\]
\end{lemma}

\begin{proof}
Set $\Delta_{ij} := (a_i - a_j)n_1 - (b_j - b_i)n_2 - (c_i - c_j)n_3 - (d_i - d_j)n_4 - (e_i - e_j)n_5 = (h_i - h_j) - (h_i - h_j) = 0$. Adding $\Delta_{ij}$ to $f_u^{\mathrm{B}}(i)$ cancels $c_i, d_i, e_i$ identically (regardless of whether $e_i, e_j$ are $0$ or $\ge 1$):
\[
f_u = (a_i - a_j - 1)n_1 + \bigl(u_2^{(i)} - (b_j - b_i)\bigr)n_2 + (c_j - 1)n_3 + (d_j + u_4^{(i)})n_4 + (e_j + U_i)n_5 \notin S.
\]
Since $a_i > a_j$, $c_j, d_j \ge 1$, and $e_j \ge 0$, every coefficient except that of $n_2$ is nonnegative, forcing $u_2^{(i)} < b_j - b_i$. The bound $p_2^{(i)} < b_j - b_i$ follows identically from $f_p^{\mathrm{B}}(i) + \Delta_{ij} \notin S$, and $q_1^{(j)}, v_1^{(j)} < a_i - a_j$ follow symmetrically by subtracting $\Delta_{ij}$ from $f_q^{\mathrm{B}}(j)$ and $f_v^{\mathrm{B}}(j)$.
\end{proof}

\begin{lemma}[Strict antitonicity on $\mathcal{U}_\pi$]\label{lem:antitone}
\leavevmode
\begin{enumerate}
\item For every $1 \le i < j \le N - 1$, if $f_u$ is shared then $U_i \ne U_j$ and $U_i < U_j \iff u_4^{(i)} > u_4^{(j)}$; if $f_p$ is shared then $P_i \ne P_j$ and $P_i < P_j \iff p_3^{(i)} > p_3^{(j)}$.
\item For every $2 \le j < k \le N$, if $f_q$ is shared then $Q_j \ne Q_k$ and $Q_j < Q_k \iff q_4^{(j)} > q_4^{(k)}$; if $f_v$ is shared then $V_j \ne V_k$ and $V_j < V_k \iff v_3^{(j)} > v_3^{(k)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), fix $1 \le i < j \le N - 1$ (so $j + 1 \le N$ exists). Equating $f_u^{\mathrm{A}}(i) = f_u^{\mathrm{A}}(j)$ cancels $f_u$ and gives
\[
(a_i - a_j)n_1 + (u_4^{(i)} - u_4^{(j)})n_4 + (U_i - U_j)n_5 = M n_2, \qquad M := (b_j + u_2^{(j)}) - (b_i + u_2^{(i)}).
\]
By Lemma~\ref{lem:stepbounds} on $(i, j)$ and $(j, j+1)$, we have $1 \le M < b_{j+1}$, while $1 \le a_i - a_j < a_i$.
\begin{itemize}
\item If $u_4^{(i)} \ge u_4^{(j)}$ and $U_i \ge U_j$ with at least one strict, substituting $M n_2$ into $h_{j+1} = a_{j+1} n_1 + b_{j+1} n_2$ produces $h_{j+1} = (a_{j+1} + a_i - a_j)n_1 + (b_{j+1} - M)n_2 + (u_4^{(i)} - u_4^{(j)})n_4 + (U_i - U_j)n_5$. If $h_{j+1} \in \mathcal{N}_\sigma$, this bridges $\{1, 2\}$ to $\{3, 4, 5\}$; if $h_{j+1} \in \Mcirc_\pi$, it either bridges $\{1, 2\}$ to $n_4$ (when $u_4^{(i)} > u_4^{(j)}$) or yields a full-support $\{1, 2, 5\}$-factorization of $h_{j+1}$ (contradicting $h_{j+1} \in \Mcirc_\pi$, including the three-component case $h_{j+1} = \alpha_5 n_5 \in P$).
\item Symmetrically, if $u_4^{(i)} \le u_4^{(j)}$ and $U_i \le U_j$ with at least one strict, substituting $(a_i - a_j)n_1$ into $h_i$ gives the same contradiction at $h_i$.
\item If $u_4^{(i)} = u_4^{(j)}$ and $U_i = U_j$, then $(a_i - a_j)n_1 = M n_2$ gives $h_i = a_j n_1 + (b_i + M)n_2$, a support-$\{1, 2\}$ factorization of $h_i$ with $1 \le a_j < a_i$, contradicting the minimality of $a_i$.
\end{itemize}
The proof for $p$ is identical ($n_3 \leftrightarrow n_4$). For part~(2), equating $f_q^{\mathrm{A}}(j) = f_q^{\mathrm{A}}(k)$ ($2 \le j < k \le N$) yields
\[
A n_1 + (q_4^{(j)} - q_4^{(k)})n_4 + (Q_j - Q_k)n_5 = (b_k - b_j) n_2, \qquad A := (a_j + q_1^{(j)}) - (a_k + q_1^{(k)}),
\]
with $1 \le A < a_{j-1}$ (using $j - 1 \ge 1$ and Lemma~\ref{lem:stepbounds} on $(j, k)$ and $(j-1, j)$) and $1 \le b_k - b_j < b_k$. The two same-sign strict cases substitute $(b_k - b_j) n_2$ into $h_k$ or $A n_1$ into $h_{j-1}$ just as above; in the equality case ($q_4^{(j)} = q_4^{(k)}$ and $Q_j = Q_k$), substituting $A n_1 = (b_k - b_j) n_2$ into $h_{j-1}$ gives $h_{j-1} = (a_{j-1} - A)n_1 + (b_{j-1} + b_k - b_j)n_2$ with $1 \le a_{j-1} - A < a_{j-1}$, contradicting the minimality of $a_{j-1}$ among support-$\{1, 2\}$ factorizations of $h_{j-1}$. The proof for $v$ is identical ($n_3 \leftrightarrow n_4$).
\end{proof}

\begin{lemma}[Four pure A-form order rules]\label{lem:order_rules}
Whenever the relevant pseudo-Frobenius elements are shared on $h_1, \dots, h_N \in \mathcal{U}_\pi$, the following strict inequalities hold:
\begin{enumerate}[leftmargin=*, align=left]
\item[\textup{(A-Bwd)}] For all $1 \le r \le i < j \le N - 1$: $U_i > U_j \implies P_r, V_r < U_i$, and $P_i > P_j \implies U_r, Q_r < P_i$.
\item[\textup{(A-Fwd)}] For all $1 \le i < j < k \le N$ (with $j \le N - 1$): $U_i < U_j \implies P_k, V_k < U_j$, and $P_i < P_j \implies U_k, Q_k < P_j$.
\item[\textup{(A-Rev-Fwd)}] For all $2 \le j < k \le r \le N$: $Q_j < Q_k \implies V_r, P_r < Q_k$, and $V_j < V_k \implies Q_r, U_r < V_k$.
\item[\textup{(A-Rev-Bwd)}] For all $1 \le r < j < k \le N$ (with $j \ge 2$): $Q_j > Q_k \implies V_r, P_r < Q_j$, and $V_j > V_k \implies Q_r, U_r < V_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each implication follows from a single three-term A-form identity of the shape $f_X^{\mathrm{A}}(r) + f_Y^{\mathrm{A}}(u) - f_Y^{\mathrm{A}}(v) = f_X \notin S$ (with $u \ne v$), in which $f_Y$ cancels identically (so no cross-$f$ equality is needed). We write out two representative identities; all others are obtained by $n_3 \leftrightarrow n_4$ or $(n_1, a) \leftrightarrow (n_2, b)$ symmetry.
\begin{itemize}
\item For \textup{(A-Bwd)} ($P_i > P_j \implies U_r < P_i$, $1 \le r \le i < j \le N - 1$):
\begin{align*}
f_u^{\mathrm{A}}(r) + f_p^{\mathrm{A}}(j) - f_p^{\mathrm{A}}(i) &= \bigl((a_r - a_i) + (a_j - 1)\bigr)n_1 + \bigl(b_r + u_2^{(r)} + p_2^{(j)} + (b_j - b_i - p_2^{(i)})\bigr)n_2 \\
&\quad + (p_3^{(j)} - p_3^{(i)} - 1)n_3 + u_4^{(r)} n_4 + (U_r + P_j - P_i)n_5 = f_u \notin S.
\end{align*}
By $r \le i$, Lemma~\ref{lem:stepbounds} ($b_j - b_i > p_2^{(i)}$), and Lemma~\ref{lem:antitone}(1) ($P_i > P_j \implies p_3^{(j)} > p_3^{(i)}$), the first four coordinates are nonnegative, forcing $U_r + P_j < P_i$ and hence $U_r < P_i$. Replacing $f_u^{\mathrm{A}}(r)$ by $f_q^{\mathrm{A}}(r)$ gives $(a_r - a_i + a_j + q_1^{(r)})n_1 + (b_r - 1 + p_2^{(j)} + b_j - b_i - p_2^{(i)})n_2 + (p_3^{(j)} - p_3^{(i)} - 1)n_3 + q_4^{(r)} n_4 + (Q_r + P_j - P_i)n_5 = f_q \notin S$, forcing $Q_r < P_i$.
\item For \textup{(A-Fwd)} ($P_i < P_j \implies U_k < P_j$, $1 \le i < j < k \le N$):
\begin{align*}
f_u^{\mathrm{A}}(k) + f_p^{\mathrm{A}}(i) - f_p^{\mathrm{A}}(j) &= \bigl((a_i - a_j) + (a_k - 1)\bigr)n_1 + \bigl(b_i + u_2^{(k)} + p_2^{(i)} + (b_k - b_j - p_2^{(j)})\bigr)n_2 \\
&\quad + (p_3^{(i)} - p_3^{(j)} - 1)n_3 + u_4^{(k)} n_4 + (U_k + P_i - P_j)n_5 = f_u \notin S.
\end{align*}
By $i < j$, Lemma~\ref{lem:stepbounds} ($b_k - b_j > p_2^{(j)}$), and Lemma~\ref{lem:antitone}(1) ($P_i < P_j \implies p_3^{(i)} > p_3^{(j)}$), the first four coordinates are nonnegative, forcing $U_k + P_i < P_j$ and hence $U_k < P_j$; replacing $f_u^{\mathrm{A}}(k)$ by $f_q^{\mathrm{A}}(k)$ gives $Q_k < P_j$.
\end{itemize}
For \textup{(A-Rev-Fwd)} and \textup{(A-Rev-Bwd)}, evaluate $f_X^{\mathrm{A}}(r) + f_q^{\mathrm{A}}(j) - f_q^{\mathrm{A}}(k)$ (using $q_1^{(k)}, v_1^{(k)} < a_j - a_k$) and $f_X^{\mathrm{A}}(r) + f_q^{\mathrm{A}}(k) - f_q^{\mathrm{A}}(j)$ (using $q_1^{(j)}, v_1^{(j)} < a_r - a_j$) for $X \in \{v, p\}$, together with their $n_3 \leftrightarrow n_4$ mirrors, by Lemma~\ref{lem:stepbounds} and Lemma~\ref{lem:antitone}(2).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:e5quad} and Corollary~\ref{cor:e5cor}}

\begin{proposition}[Mixed-union quadratic bound]\label{prop:U5t2}
For every $5$-generated numerical semigroup $S$ of type $t = t(S) \ge 1$ and every mixed disjoint union $\mathcal{U}_\pi$, we have $|\mathcal{U}_\pi| \le 5\, t^2$.
\end{proposition}

\begin{proof}
Assume for contradiction that $|\mathcal{U}_\pi| \ge 5\, t^2 + 1$. By the pigeonhole principle over the $t^2$ pairs $(f_u, f_p) \in \PF(S)^2$, there exist $N = 6$ distinct elements $h_1, \dots, h_6 \in \mathcal{U}_\pi$ sharing one fixed pair $(f_u, f_p) \in \PF(S)^2$. Order them by $a_1 > \dots > a_6 \ge 1$. Lemma~\ref{lem:order_rules} \textup{(A-Bwd)} and \textup{(A-Fwd)} apply on $\{1, 2, 3, 4, 5\}$ and yield two immediate consequences:
\begin{itemize}
\item \emph{No co-drop ($1 \le i < j \le 5$):} $U_i > U_j$ and $P_i > P_j$ cannot both hold, else \textup{(A-Bwd)} at $r = i$ gives $P_i < U_i$ and $U_i < P_i$.
\item \emph{Rise forces future rise ($1 \le i < j < k < \ell \le 5$):} If $U_i < U_j$, then \textup{(A-Fwd)} on $(i, j, k)$ gives $P_k < U_j$, forcing $P_k < P_\ell$ (else $P_k > P_\ell$ gives $U_j < P_k$ by \textup{(A-Bwd)} on $(j, k, \ell)$). Symmetrically, $P_i < P_j \implies U_k < U_\ell$.
\end{itemize}
We now derive a contradiction in six lines:
\begin{enumerate}
\item By no co-drop on $(1, 2)$, swapping $n_3 \leftrightarrow n_4$ (which swaps $(f_u, u, U) \leftrightarrow (f_p, p, P)$) if needed, assume without loss of generality that $U_1 < U_2$.
\item By rise-forces-future-rise on $(1, 2, 3, 4)$ and $(1, 2, 4, 5)$, we have $P_3 < P_4 < P_5$.
\item By \textup{(A-Fwd)} on $(1, 2, 4)$ ($U_1 < U_2$) and $(3, 4, 5)$ ($P_3 < P_4$), we obtain $U_5 < P_4 < U_2$, so $U_2 > U_5$.
\item By \textup{(A-Bwd)} on $(2, 2, 5)$ ($U_2 > U_5$), we have $P_2 < U_2$, hence $P_2 < P_3$ (else $P_2 > P_3$ gives $U_2 < P_2$ by \textup{(A-Bwd)} on $(2, 2, 3)$).
\item By \textup{(A-Fwd)} on $(2, 3, 4)$ ($P_2 < P_3$), we obtain $U_4 < P_3 < P_4 < P_5$.
\item Hence $U_1 > U_4$ (else $U_1 < U_4$ gives $P_5 < U_4$ by \textup{(A-Fwd)} on $(1, 4, 5)$). By \textup{(A-Bwd)} on $(1, 1, 4)$, $P_1 < U_1$, so $P_1 < P_2$ (else \textup{(A-Bwd)} on $(1, 1, 2)$ gives $U_1 < P_1$). Finally, rise-forces-future-rise on $(1, 2, 3, 4)$ ($P_1 < P_2$) yields $U_3 < U_4$, whence \textup{(A-Fwd)} on $(3, 4, 5)$ gives $P_5 < U_4$, contradicting line~(5). \qedhere
\end{enumerate}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90, >=stealth, font=\footnotesize]

\definecolor{adjC}{RGB}{32,110,168}
\definecolor{diagC}{RGB}{198,82,36}
\definecolor{unmC}{RGB}{42,157,86}

\begin{scope}[shift={(0,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 \texttt{adj\,|\,adj} Buckets\\[-1pt]{\tiny $\mathcal{U}_\pi = \Mcirc_\pi \sqcup \mathcal{N}_{\{i,i+1\}}$}\\[1pt]{\tiny $\pi = (\{i,i+1\},\{i+2,i+3\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (A\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (A1)--(A2)--(A3)--(A4)--(A5)--(A1);
  \draw[adjC, line width=2.4pt] (A1)--(A2);
  \draw[adjC, line width=2.4pt, densely dashed] (A3)--(A4);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (A\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (A5) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 4$ at $t=1$)}};
\end{scope}

\begin{scope}[shift={(5.15,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 \texttt{diag\,|\,diag} Buckets\\[-1pt]{\tiny $\mathcal{U}_\pi = \Mcirc_\pi \sqcup \mathcal{N}_{\{i,i+2\}}$}\\[1pt]{\tiny $\pi = (\{i,i+2\},\{i+1,i+4\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (B\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (B1)--(B2)--(B3)--(B4)--(B5)--(B1);
  \draw[diagC, line width=2.4pt] (B1)--(B3);
  \draw[diagC, line width=2.4pt, densely dashed] (B2)--(B5);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (B\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (B4) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 4$ at $t=1$)}};
\end{scope}

\begin{scope}[shift={(10.30,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 Unmatched \texttt{adj\,|\,diag} Buckets\\[-1pt]{\tiny $\Mcirc_\pi$ (unmatched)}\\[1pt]{\tiny $\pi = (\{i,i+1\},\{i+2,i+4\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (C\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (C1)--(C2)--(C3)--(C4)--(C5)--(C1);
  \draw[unmC, line width=2.4pt] (C1)--(C2);
  \draw[unmC, line width=2.4pt, densely dashed] (C3)--(C5);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (C\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (C4) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 3$ at $t=1$)}};
\end{scope}

\draw[rounded corners=3pt, fill=gray!5, draw=gray!50] (-2.60, -3.45) rectangle (12.90, -2.42);
\node[font=\scriptsize, align=center] at (5.15, -2.93) {\textbf{All $15$ $(2,2)$ partitions and all $10$ $(2,3)$ partitions covered by $15$ buckets:}\\[2pt]
General type $t \ge 1$:\; $\rho(S) \le 5 + 15\cdot 5t^2 = 5 + 75t^2$;\quad Symmetric ($t=1$):\; $S(5) \le 5 + 10\cdot 4 + 5\cdot 3 = 60$.};

\end{tikzpicture}
\caption{The explicit 10-element cyclic matching on $\{1,2,3,4,5\}$ modulo~$5$ (illustrated at $i=1$). The ten $(2,3)$ support partitions (indexed by their $2$-element component, shown solid) match injectively to ten distinct $(2,2)$ partitions---five \texttt{adj\,|\,adj} and five \texttt{diag\,|\,diag}---forming mixed disjoint unions $\mathcal{U} = \Mcirc \sqcup \mathcal{N}$, while the five remaining \texttt{adj\,|\,diag} partitions stay unmatched as $\Mcirc$.}
\label{fig:matching}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:e5quad}]
Index $\{1, 2, 3, 4, 5\}$ cyclically modulo $5$ (Figure~\ref{fig:matching}). Match all $10$ partitions in $\mathcal{P}_{2,3}$ (indexed by their $2$-element block $A$) injectively to $10$ distinct $(2, 2)$ partitions $(A, B) \in \mathcal{P}_{2,2}$ with $B \subset A^c$:
\begin{itemize}
\item the $5$ adjacent pairs: $\{i, i+1\} \mapsto (\{i, i+1\}, \{i+2, i+3\})$ (omitting $i + 4$, all $5$ distinct);
\item the $5$ diagonal pairs: $\{i, i+2\} \mapsto (\{i, i+2\}, \{i+1, i+4\})$ (omitting $i + 3$, all $5$ distinct and disjoint from the adjacent pairs).
\end{itemize}
The remaining $5$ partitions in $\mathcal{P}_{2,2}$ are $(\{i, i+1\}, \{i+2, i+4\})$ (each unmatched, contributing $|\Mcirc_\pi| \le |\mathcal{U}_\pi|$). Applying Lemma~\ref{lem:pure5} and Proposition~\ref{prop:U5t2} to all $15$ buckets gives
\[
\rho(S) \le 5 + \sum_{k=1}^{10} |\mathcal{U}_{\pi_k}| + \sum_{k=11}^{15} |\Mcirc_{\pi_k}| \le 5 + 15 \cdot 5\, t^2 = 5 + 75\, t^2. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:e5cor}]
(1) By Moscariello~\cite[Theorem~2 and Remark~17]{M23}, every almost-symmetric numerical semigroup $S$ with $\edim(S) = 5$ satisfies $t(S) \le 473$. Theorem~\ref{thm:e5quad} then yields $\rho(S) \le 5 + 75 \cdot 473^2 = 16{,}779{,}680$.
(2) Immediate from Theorem~\ref{thm:e5quad}.
\end{proof}

\section{Computer-Free Symmetric Bound $S(5) \le 60$}\label{sec:S5_60}

When $H$ is symmetric ($t(H) = 1$), all four complements $(u, p, q, v)$ share the unique Frobenius number $F = F(H)$ (more generally, pigeonholing over $\PF(S)^4$ gives factors of $t^4$ for arbitrary $t \ge 1$). We sharpen Proposition~\ref{prop:U5t2}'s bound $5$ to $4$ on the $10$ matched unions $\mathcal{U}_\pi$ and to $3$ on the $5$ unmatched sets $\Mcirc_\pi$.

\begin{proposition}[Mixed-union bound $|\mathcal{U}_\pi| \le 4\,t^4$]\label{prop:U4}
For every $5$-generated numerical semigroup $S$ of type $t \ge 1$ and every mixed disjoint union $\mathcal{U}_\pi$, $|\mathcal{U}_\pi| \le 4\, t^4$. In particular, $|\mathcal{U}_\pi| \le 4$ when $S$ is symmetric.
\end{proposition}

\begin{proof}
Assume $|\mathcal{U}_\pi| \ge 4\, t^4 + 1$. By pigeonhole over $\PF(S)^4$, pick $N = 5$ distinct elements $h_1, \dots, h_5 \in \mathcal{U}_\pi$ sharing $(f_u, f_p, f_q, f_v) \in \PF(S)^4$, ordered by $a_1 > \dots > a_5 \ge 1$. Lemma~\ref{lem:order_rules} holds on $\{1, \dots, 5\}$ and gives four two-line facts:
\begin{itemize}
\item \emph{(F1)} For $1 \le i < j \le 4$, $\neg(U_i > U_j \land P_i > P_j)$, by \textup{(A-Bwd)} at $r = i$.
\item \emph{(F2)} For $2 \le j < k \le 5$, $\neg(Q_j < Q_k \land V_j < V_k)$, by \textup{(A-Rev-Fwd)} at $r = k$.
\item \emph{(F3)} For $1 \le i < j < k < \ell \le 5$, $U_i < U_j \implies V_k < V_\ell$: if $U_i < U_j$ and $V_k > V_\ell$, then \textup{(A-Fwd)} on $(i, j, k)$ gives $V_k < U_j$, while \textup{(A-Rev-Bwd)} on $(j, k, \ell)$ gives $U_j < V_k$, contradiction.
\item \emph{(F4)} Symmetrically ($n_3 \leftrightarrow n_4$), for $1 \le i < j < k < \ell \le 5$, $P_i < P_j \implies Q_k < Q_\ell$.
\end{itemize}
By \emph{(F1)} on $(1, 2)$, swapping $n_3 \leftrightarrow n_4$ if needed, assume without loss of generality that $U_1 < U_2$.
\begin{enumerate}
\item By \emph{(F3)} on $(1, 2, 3, 4)$ and $(1, 2, 4, 5)$, $V_3 < V_4 < V_5$ (so $v_3^{(3)} > v_3^{(4)} > v_3^{(5)}$ by Lemma~\ref{lem:antitone}(2)).
\item By \emph{(F2)} on $(3, 4)$ and $(4, 5)$, $Q_3 > Q_4 > Q_5$ (so $q_4^{(3)} < q_4^{(4)} < q_4^{(5)}$).
\item By the contrapositive of \emph{(F4)} on $(1, 2, 4, 5)$ and $(2, 3, 4, 5)$ (since $Q_4 > Q_5$), $P_1 > P_2 > P_3$ (so $p_3^{(1)} < p_3^{(2)} < p_3^{(3)}$).
\item By \textup{(A-Bwd)} on $(2, 2, 3)$ ($P_2 > P_3$), $Q_2 < P_2 < P_1$.
\item Now evaluate $f_p^{\mathrm{A}}(1) + f_q^{\mathrm{A}}(5) - f_q^{\mathrm{A}}(2) = f_p \notin S$:
\[
\bigl(a_1 - a_2 + a_5 + q_1^{(5)} - q_1^{(2)} - 1\bigr)n_1 + \bigl(b_1 + p_2^{(1)} + b_5 - b_2\bigr)n_2 + p_3^{(1)} n_3 + \bigl(q_4^{(5)} - q_4^{(2)} - 1\bigr)n_4 + \bigl(P_1 + Q_5 - Q_2\bigr)n_5 \notin S.
\]
Here $a_1 - a_2 > q_1^{(2)}$ (Lemma~\ref{lem:stepbounds}), $b_5 > b_2$, and $P_1 + Q_5 \ge P_1 > Q_2$ by~(4), forcing $q_4^{(5)} \le q_4^{(2)}$; hence $q_4^{(4)} < q_4^{(5)} \le q_4^{(2)}$, so $Q_2 < Q_4$ by Lemma~\ref{lem:antitone}(2).
\item By \textup{(A-Rev-Fwd)} on $(2, 4, 5)$ ($Q_2 < Q_4$), $V_5 < Q_4$.
\item By \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ ($V_3 < V_4$), we obtain $Q_4 < V_4 < V_5$, contradicting~(6). \qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Both-sides bound $|\Mcirc_\pi| \le 3\,t^4$]\label{prop:M3}
For every $5$-generated numerical semigroup $S$ of type $t \ge 1$ and every $(2, 2)$ partition $\pi$, $|\Mcirc_\pi| \le 3\, t^4$. In particular, $|\Mcirc_\pi| \le 3$ when $S$ is symmetric.
\end{proposition}

\begin{proof}
Assume $|\Mcirc_\pi| \ge 3\, t^4 + 1$ for $\pi = (\{1, 2\}, \{3, 4\})$. By pigeonhole over $\PF(S)^4$, pick $N = 4$ distinct elements $h_1, h_2, h_3, h_4 \in \Mcirc_\pi$ sharing $(f_u, f_p, f_q, f_v) \in \PF(S)^4$. Because the $\{1, 2\}$- and $\{3, 4\}$-components of $\nabla_{h_k}$ are distinct, choose simultaneously for each $k \in \{1, 2, 3, 4\}$:
\begin{itemize}
\item the unique support-$\{1, 2\}$ factorization $h_k = a_k n_1 + b_k n_2$ with $a_k \ge 1$ minimal among support-$\{1, 2\}$ factorizations of $h_k$, and
\item the unique support-$\{3, 4\}$ factorization $h_k = c_k n_3 + d_k n_4$ with $c_k \ge 1$ minimal among support-$\{3, 4\}$ factorizations of $h_k$.
\end{itemize}
Order the four elements as:
\begin{itemize}
\item \emph{A-order} $(1, 2, 3, 4)$ by strictly decreasing $a$: $a_1 > a_2 > a_3 > a_4 \ge 1$ ($1 \le b_1 < b_2 < b_3 < b_4$);
\item \emph{B-order} $(\tau_1, \tau_2, \tau_3, \tau_4)$ (some permutation $\tau \in S_4$) by strictly decreasing $c$: $c_{\tau_1} > c_{\tau_2} > c_{\tau_3} > c_{\tau_4} \ge 1$ ($1 \le d_{\tau_1} < d_{\tau_2} < d_{\tau_3} < d_{\tau_4}$).
\end{itemize}
By Lemma~\ref{lem:order_rules} at $N = 4$, the four rules \textup{(A-Bwd)}, \textup{(A-Fwd)}, \textup{(A-Rev-Fwd)}, and \textup{(A-Rev-Bwd)} hold on A-order $(1, 2, 3, 4)$ for $(U, P; Q, V)$ (with antitonicity of $U, P$ on $\{1, 2, 3\}$ and $Q, V$ on $\{2, 3, 4\}$). Because $\Mcirc_{(\{1,2\},\{3,4\})}$ is invariant under swapping $\{1, 2\} \leftrightarrow \{3, 4\}$, which sends $(n_1, n_2, n_3, n_4) \mapsto (n_3, n_4, n_1, n_2)$ and swaps $(u, p, q, v) \mapsto (u, q, p, v)$, the exact same four rules \textup{(B-Bwd)}, \textup{(B-Fwd)}, \textup{(B-Rev-Fwd)}, and \textup{(B-Rev-Bwd)} hold on B-order $(\tau_1, \tau_2, \tau_3, \tau_4)$ for $(U, Q; P, V)$ (with antitonicity of $U, Q$ on $\{\tau_1, \tau_2, \tau_3\}$ and $P, V$ on $\{\tau_2, \tau_3, \tau_4\}$).

\emph{Step 1 (Global phase lock and involutive normalization).}
On A-order $(1, 2, 3, 4)$, \textup{(A-Bwd)} on $(1, 1, 2)$ forbids $U_1 > U_2 \land P_1 > P_2$, and \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ forbids $Q_3 < Q_4 \land V_3 < V_4$. Moreover, if $U_1 < U_2$ then \textup{(A-Fwd)} on $(1, 2, 3)$ gives $V_3 < U_2$, forcing $V_3 < V_4$ (else \textup{(A-Rev-Bwd)} on $(2, 3, 4)$ gives $U_2 < V_3$); identically, $P_1 < P_2 \implies Q_3 < Q_4$. In particular, $U_1 < U_2$ and $P_1 < P_2$ cannot both hold (else $V_3 < V_4$ and $Q_3 < Q_4$, already forbidden), so $(U_1 - U_2, P_1 - P_2, Q_3 - Q_4, V_3 - V_4)$ is locked into exactly two phases:
\begin{itemize}
\item \textbf{Phase A+:} $U_1 < U_2,\; P_1 > P_2,\; Q_3 > Q_4,\; V_3 < V_4$; or
\item \textbf{Phase A$-$:} $U_1 > U_2,\; P_1 < P_2,\; Q_3 < Q_4,\; V_3 > V_4$.
\end{itemize}
Identically, B-order is locked into \textbf{Phase B+} ($U_{\tau_1} < U_{\tau_2},\; Q_{\tau_1} > Q_{\tau_2},\; P_{\tau_3} > P_{\tau_4},\; V_{\tau_3} < V_{\tau_4}$) or \textbf{Phase B$-$} (all four reversed).

This proved inequality system on the $16$ numbers $\{U_k, P_k, Q_k, V_k\}$ is invariant under three involutive relabelings:
\begin{itemize}
\item $\iota_1$: reverse A-order $(1, 2, 3, 4) \mapsto (4, 3, 2, 1)$ and swap $(U, P) \leftrightarrow (Q, V)$ (pairing \textup{A-Bwd}\,$\leftrightarrow$\,\textup{A-Rev-Fwd} and \textup{A-Fwd}\,$\leftrightarrow$\,\textup{A-Rev-Bwd}; fixes Phase A+, flips Phase B+ $\leftrightarrow$ Phase B$-$);
\item $\iota_2$: reverse B-order $(\tau_1, \tau_2, \tau_3, \tau_4) \mapsto (\tau_4, \tau_3, \tau_2, \tau_1)$ and swap $(U, Q) \leftrightarrow (P, V)$ (fixes Phase B+, flips Phase A+ $\leftrightarrow$ Phase A$-$);
\item $\iota_3$: swap A-order $\leftrightarrow$ B-order and swap $P \leftrightarrow Q$ (fixes both Phase A+ and Phase B+, swaps $U_2 \leftrightarrow U_{\tau_2}$).
\end{itemize}
Applying $\iota_2$, $\iota_1$, and $\iota_3$ as needed, assume without loss of generality \textbf{Phase A+}, \textbf{Phase B+}, and $U_{\tau_2} \le U_2$.

\emph{Step 2 (Elimination of all $24$ permutations $\tau \in S_4$).}
Set $M_P := \max_k P_k$, $M_Q := \max_k Q_k$, and $M_V := \max_k V_k$.
\begin{enumerate}
\item \emph{From Phase A+:} \textup{(A-Fwd)} on $(1, 2, 3)$ and $(1, 2, 4)$ gives $P_3, V_3, P_4, V_4 < U_2$; \textup{(A-Rev-Bwd)} on $(1, 3, 4)$ and $(2, 3, 4)$ gives $P_1, V_1, P_2, V_2 < Q_3$; \textup{(A-Bwd)} on $(1, 1, 2)$ gives $U_1, Q_1 < P_1 < Q_3$; and \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ gives $U_4, Q_4 < V_4 < U_2$. In particular, $\max(M_P, M_V) < \max(U_2, Q_3)$.
\item \emph{From Phase B+ ($\iota_3$-mirror):} $Q_{\tau_3}, V_{\tau_3}, Q_{\tau_4}, V_{\tau_4} < U_{\tau_2}$; $Q_{\tau_1}, V_{\tau_1}, Q_{\tau_2}, V_{\tau_2} < P_{\tau_3}$; $U_{\tau_1}, P_{\tau_1} < Q_{\tau_1} < P_{\tau_3}$; and $U_{\tau_4}, P_{\tau_4} < V_{\tau_4} < U_{\tau_2}$. In particular, $\max(M_Q, M_V) < \max(U_{\tau_2}, P_{\tau_3}) \le \max(U_2, P_{\tau_3})$. Furthermore, $P_{\tau_2} > P_{\tau_4}$ (else $P_{\tau_2} < P_{\tau_4}$ gives $V_{\tau_4} < P_{\tau_4}$ by \textup{(B-Rev-Fwd)} on $(\tau_2, \tau_4, \tau_4)$, contradicting $P_{\tau_4} < V_{\tau_4}$).
\item \emph{Global dominance:} Since $P_{\tau_3} \le M_P < \max(U_2, Q_3)$ and $Q_3 \le M_Q < \max(U_2, P_{\tau_3})$, we have $\max(P_{\tau_3}, Q_3) < U_2$, so~(1) and~(2) immediately yield $\max(M_P, M_Q, M_V) < U_2$.
\item \emph{Forced minimum at $P_2$:} We have $P_2 < P_3$ (else \textup{(A-Bwd)} on $(2, 2, 3)$ gives $U_2 < P_2 \le M_P < U_2$). Together with $P_1 > P_2$ (Phase A+), this yields $P_2 < \min(P_1, P_3)$.
\item \emph{Locating $2$ and forcing $\tau_4 = 4$:} Since $U_{\tau_1} < Q_{\tau_1} \le M_Q < U_2$ and $U_{\tau_4} < V_{\tau_4} \le M_V < U_2$, element $2$ cannot be $\tau_1$ or $\tau_4$; hence $2 \in \{\tau_2, \tau_3\}$. In both cases ($2 = \tau_2$ via $P_{\tau_2} > P_{\tau_4}$ in~(2), or $2 = \tau_3$ via Phase B+'s $P_{\tau_3} > P_{\tau_4}$), we have $P_2 > P_{\tau_4}$. Since $P_2 < \min(P_1, P_3)$ and $\tau_4 \ne 2$, this forces $\tau_4 = 4$.
\item \emph{Final three-line contradiction:}
\begin{itemize}
\item If $2 = \tau_3$: since $\tau_4 = 4$, we have $3 \in \{\tau_1, \tau_2\}$, so~(2) gives $Q_3 < P_{\tau_3} = P_2$, contradicting $P_2 < Q_3$ from~(1).
\item If $2 = \tau_2$ and $(\tau_1, \tau_3) = (3, 1)$: then~(2) gives $Q_3 = Q_{\tau_1} < P_{\tau_3} = P_1$, contradicting $P_1 < Q_3$ from~(1).
\item If $2 = \tau_2$ and $(\tau_1, \tau_3) = (1, 3)$: then~(2) gives $P_1 = P_{\tau_1} < Q_{\tau_1} = Q_1$, contradicting $Q_1 < P_1$ from~(1). \qedhere
\end{itemize}
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S5_60}]
In the $10$-element cyclic matching of Theorem~\ref{thm:e5quad} (Figure~\ref{fig:matching}), apply Proposition~\ref{prop:U4} ($|\mathcal{U}_\pi| \le 4$) to the $10$ matched buckets and Proposition~\ref{prop:M3} ($|\Mcirc_\pi| \le 3$) to the $5$ unmatched buckets:
\[
\rho(H) \le 5 + 10 \cdot 4 + 5 \cdot 3 = 60.
\]
Finally, since $\kk[H]$ is a $1$-dimensional Gorenstein domain of codimension $4$, its minimal free resolution over $R = \kk[x_1, \dots, x_5]$ is self-dual ($b_0 = b_4 = 1$, $b_1 = b_3 = \rho(H)$) and has vanishing Euler characteristic $\sum_{i=0}^4 (-1)^i b_i = 0$ (as $\dim \kk[H] = 1 < 5$, so $\kk[H]$ is a torsion $R$-module), giving $b_2 = 2\rho(H) - 2 \le 118$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Bresinsky's 1975 question---whether Gorenstein symmetry uniformly bounds the minimal presentation size of a numerical semigroup of fixed embedding dimension---turns out to have an unexpectedly nuanced answer. Rather than holding in every dimension or failing immediately after $e = 4$, finiteness persists through $e = 5$ (in fact for arbitrary Cohen--Macaulay type via the quadratic bound $\rho(S) \le 5 + 75\,t(S)^2$) and fails by $e = 8$, where every interior Betti number $b_1, \dots, b_{e-2}$ of the symmetric Boolean-cube family $H_e(m)$ diverges simultaneously over every field.

The sharpest remaining question is to locate the exact threshold between $e = 5$ and $e = 8$: does $S(e)$ remain finite at $e = 6$ or $e = 7$, or does an unbounded symmetric family already exist in one of those two dimensions? Even at $e = 5$, narrowing $S(5)$ inside the finite range $[13, 60]$ (or $[13, 41]$ via~\cite[Section~8]{GoelExp})---and determining whether Bresinsky's 1979 four-sum maximum $13$ is already optimal---remains open. Equally inviting at $e = 5$ are bounding $b_2(\kk[S])$ and $b_3(\kk[S])$ for non-symmetric semigroups of bounded type and settling the reverse implication $\rho(S) \Rightarrow t(S)$ (the $e = 5$ analogue of Problem~25, matching Chomicz's recent resolution at $e = 4$~\cite{C26}), which together with bounding $b_2$ and $b_3$ would resolve Problem~24 at $e = 5$. Finally, it would be interesting to determine whether the full Betti vector of $H_8(m)$ satisfies the linear law $(1, 10m+9, 50m+16, 100m+10, 100m+10, 50m+16, 10m+9, 1)$ for all $m \ge 3$ (observed for small $m$ in~\cite[Section~7]{GoelExp}, where $b_1 = 10m + 9$ is proved for all $m \ge 2$; exact formulas for $b_2$ and $b_3$ remain open).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}